\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,left=28mm,right=28mm,top=28mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage[scaled=.94]{inconsolata}
\usepackage{microtype,booktabs,enumitem,fancyhdr,xcolor,titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{19364E}
\definecolor{accent}{HTML}{006D6A}
\definecolor{muted}{HTML}{496173}
\hypersetup{colorlinks=true,citecolor=accent,linkcolor=ink,urlcolor=accent,
  pdftitle={A pressure formula for the critical almost Mathieu spectrum},
  pdfauthor={Yunkang Wang},
  pdfsubject={Mathematical physics, AI-generated research draft for independent review}}
\titleformat{\section}{\normalfont\Large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing{\section}{0pt}{3ex plus .7ex minus .4ex}{1.5ex}
\titlespacing{\subsection}{0pt}{2ex plus .4ex minus .3ex}{.8ex}
\setlist{leftmargin=1.7em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\T}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\bH}{\dim_{\mathrm H}}

\newcommand{\cR}{\mathcal R}
\newcommand{\cF}{\mathcal F}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\dn}[1]{\|#1\|_{\R/\Z}}
\newcommand{\win}[1]{[-#1,#1)}
\newcommand{\col}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\np}[1]{\mathfrak n_E\!\left(#1\right)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\newcommand{\cA}{\mathcal A}

\newcommand{\Tr}{\operatorname{Tr}}
\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries\footnotesize MATHEMATICAL PHYSICS\hfill PRIVATE DRAFT 20 DEC 2026\enspace / \enspace REVISED 23 DEC 2026}
\par\vspace{4mm}
{\raggedright\color{ink}\bfseries\fontsize{24}{27}\selectfont

A pressure formula for the critical\\[1pt]almost Mathieu spectrum\par}
\par\vspace{2.5mm}
\noindent{\sffamily\bfseries\color{ink}\large Yunkang Wang}\par
\vspace{.6mm}
\noindent{\sffamily\small\color{muted}School of Geological Engineering and Geomatics,
Chang'an University, Xi'an, China}\par
\vspace{1.7mm}
\noindent{\sffamily\footnotesize\color{accent}AI-generated research draft
\enspace\textbullet\enspace Independent verification pending}
\par\vspace{2.4mm}
\hrule height .5pt
\newcommand{\st}{\tau}
\newcommand{\Ds}{\mathcal D}
\newcommand{\uc}{\mathfrak u}
\newcommand{\colnorm}[1]{\|#1\|_{\mathrm{col}}}
\newcommand{\calG}{\mathcal G}
\newcommand{\calW}{\mathcal W}
\newcommand{\calV}{\mathcal V}
\newcommand{\E}{\mathbb E}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\asN}{\asymp_{\!N}}
\newcommand{\lesN}{\lesssim_{\!N}}
\vspace{4mm}
\noindent\textbf{Abstract.}
We propose a formula for the dimension of the critical almost Mathieu
spectrum. At the denominators of the frequency take the endpoint
weights of a finite, open, signed-sine chain. The mean logarithm of
a power sum of these weights gives a pressure. For any ergodic
Gauss-invariant probability with a power bound on the digit tail,
the zero of this pressure gives the almost sure Hausdorff, packing,
box and quasi-Assouad dimensions. In the Lebesgue class the pressure
has infinite negative right derivative at zero. In particular the
proposed dimension lies strictly between zero and one half.
For the Gauss probability the mean pressure per digit has error
$O(\log^7(2n)/n)$. The two main comparisons are a relative estimate
for scattering by a column of short translations and a change
of frequency with exact density-of-states marginals.
\par\vspace{3mm}
\noindent{\small\color{muted}\textbf{Status.} Candidate proof.
The analytic estimates and claims of priority require independent
review. The formula specifies a real number by finite-chain integrals
and a limit. The constants in the error estimate have not been
evaluated to give a decimal enclosure.}
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{1.85em}}
\makeatother
\tableofcontents
\endgroup
\vfill
\noindent{\small\color{muted}All logarithms are natural. No assertion
of invariance under an arbitrary change of prefix is used as input.}
\clearpage

\section{Results and method}\label{sec:results}
For $0<\alpha<1$ irrational consider the family on $\ell^2(\Z)$
\[
 (H_{\alpha,x}f)_j=f_{j+1}+f_{j-1}
                    +2\cos(2\pi(x+j\alpha))f_j,\qquad x\in\T=\R/\Z .
\]
Let $K_\alpha$ be its common spectrum. Write
$\alpha=[0;a_1,a_2,\ldots]$, $p_n/q_n=[0;a_1,\ldots,a_n]$,
$p_0=0$, $q_0=1$, and $G\alpha=\{1/\alpha\}$.
For $q=q_n$ form the $q$ by $q$ symmetric tridiagonal matrix
$J_q$ with zero diagonal and off-diagonal entries
\[
                  s_j=2\sin(\pi j\alpha),\qquad 1\le j<q .
\]
Use the actual value of $\alpha$ in this matrix. The eigenvalues
are simple. Write $h_i$ for the squared moduli of the first components
of an orthonormal eigenbasis, in order of increasing eigenvalues.
These positive numbers sum to one. Put
\begin{equation}\label{eq:X}
 X_n(\alpha,s)=\log\sum_{i=1}^{q_n}(h_i/q_n)^s,\qquad s\ge0 .
\end{equation}

\begin{theorem}[Pressure and dimension]\label{thm:main}
Let $\mathbb P$ be a $G$-invariant ergodic probability on the irrational
frequencies with $\mathbb P\{a_1>v\}\le C v^{-\eta}$ for $v\ge1$,
where $0<\eta\le1$. Set $\ell=\int\log(1/x)\dd\mathbb P(x)$.
There is a continuous convex function $P$ on $[0,\infty)$ such that
for each $s_*>0$
\begin{equation}\label{eq:mean}
 \sup_{0\le s\le s_*}
     |n^{-1}\E X_n(\alpha,s)-P(s)|
       \le C_{s_*,\mathbb P}\,n^{-\eta}\log^7(2n).
\end{equation}
Almost surely $X_n(\alpha,s)/n\to P(s)$ simultaneously for all $s\ge0$.
One has $P(0)=\ell$, $P(1)=-\ell$ and
$P(t)-P(s)\le-\ell(t-s)$ for $t>s\ge0$.
Its unique zero $\kappa_{\mathbb P}\in(0,1/2]$ satisfies, almost surely,
\begin{equation}\label{eq:dimension}
 \bH K_\alpha=\dim_{\mathrm P} K_\alpha
   =\underline{\dim}_{\mathrm B}K_\alpha
   =\overline{\dim}_{\mathrm B}K_\alpha
   =\dim_{\mathrm{qA}}K_\alpha=\kappa_{\mathbb P}.
\end{equation}
The same holds for the intersection with any open interval meeting
the spectrum. The Assouad spectrum is constant on $(0,1)$.
\end{theorem}

\begin{theorem}[Lebesgue class]\label{thm:gauss}
For the Gauss probability $\dd\mathfrak g(x)=\dd x/((1+x)\log 2)$,
one has $\ell=\pi^2/(12\log 2)$ and
\begin{equation}\label{eq:strict}
 P(s)\le\ell-c s\log(1/s)\quad (0<s<s_0),\qquad
               0<\kappa_{\mathfrak g}<1/2 .
\end{equation}
In particular the number specified in \eqref{eq:mean}--\eqref{eq:dimension}
with $\mathbb P=\mathfrak g$ is the almost sure Hausdorff dimension
for Lebesgue measure.
\end{theorem}

Here $\dim_{\mathrm P}$ is packing dimension and the two box dimensions
use upper and lower limits of logarithmic covering numbers. We use
quasi-Assouad dimension with the restriction $0<r\le R^{1+\delta}<R<1$
and then let $\delta\downarrow0$. At parameter $0<\vartheta<1$
the Assouad spectrum uses $r=R^{1/\vartheta}$. All these dimensions
refer to the set of energies. Measures on that set can have other
dimensions.

\subsection{Context}
Qu and Wang \cite[Remark 1.2(i)]{QW} discuss Bellissard's conjecture
in the almost sure form. Becker, Jitomirskaya and Krasovsky \cite{BJK}
discuss the stronger invariance under a change of finitely many
initial continued fraction digits, including deletion and insertion.
Zhan \cite{Zhan} gives an argument for almost sure constancy.
Liu, Lv, Qu and Wang \cite[Theorems~1.1 and~1.2]{LLQW} report tail
invariance and equality of the local and global Hausdorff dimensions.
Their Section~1.5 asks for a formula for the common value and explores
a numerical proxy based on rational Chambers polynomials.

Our proposed formula uses the actual irrational frequency in each
finite chain. It identifies the dimension with a pressure zero and
predicts a strict upper bound of $1/2$ in the Lebesgue class.
It gives neither a certified decimal enclosure nor a comparison
with $4/9$. The proof does not assume tail invariance. The bounds in \cite{BJK,QW} motivate the
question of strictness in \eqref{eq:strict}. We use the signed-sine
representation as in \cite{BJK}, the solution windows and second
solution formula of \cite{QW}, and two identities from Li and You
\cite[Lemma 6.2 and (6.31)]{LY}. We give details of the comparisons
used below.

\subsection{Two estimates with different roles}
Let $\nu$ be the density of states. Let $u_j(E)$ be the orthonormal
polynomials at the endpoint of the infinite signed-sine chain, with
the signed leading coefficients fixed in Section~\ref{sec:model}.
The quantity
\[
      W_n(E)=q_n S_{q_n}(E),\qquad S_k(E)=\sum_{j=0}^{k-1}u_j(E)^2
\]
determines local radii. The continuous version of the sum in
\eqref{eq:X} is $Z_n(s)=q_n\int W_n^{-s}\dd\nu$.
We prove two estimates. The first compares a local integral at
level $N$ to its global value using an arbitrary center at level $n$.
It gives a measure on nested intervals for a lower dimension bound.
The second relates the global integral of the ratio of scales to
a model with the first $n$ digits deleted. It gives, for $N=n+l$
and $n,l\ge N/3$,
\begin{equation}\label{eq:almost}
 \E\sup_{0\le s\le s_*}
  |X_N(\alpha,s)-X_n(\alpha,s)-X_l(G^n\alpha,s)|
       \le C_{s_*,\mathbb P} N^{1-\eta}\log^7(2N).
\end{equation}
No speed of mixing of the digit process is assumed.

Both comparisons must preserve integrals dominated by very small sets.
For the first we use a pair of oppositely moving amplitudes. We estimate
an entire column of short noncommutative polynomials, with an error
relative to the amplitude at the input energy. The column is weighted
by a positive test of a prescribed spatial scale in energy. Only one
direction of a moment estimate is needed for each of the two inequalities.
For the second comparison a real-line representation supplies an exact
coupling of the two densities of states. The double sine gives the
change of the polynomial kernels. We control the two conditional
errors separately before composing the couplings.

\section{The rotation algebra and the endpoint}\label{sec:model}

Write $\theta=\pi\alpha$, let $S e_j=e_{j+1}$ and let $M$ multiply
$e_j$ by $\exp(\ii\phi_j)$, with $\phi_j=y+j\theta$. We take the
direct integral over $y$ modulo $2\pi$ with normalized measure.
Then $MS=\e^{\ii\theta}SM$. Put
\[
  W(a,b)=\e^{\ii\theta ab/2}S^aM^b,\quad
  U=-\ii MS,\quad V=\ii M^{-1}S,\qquad
  H=U+V+U^*+V^* .
\]
Here $W(a,b)$ is a unitary. The symbols $W_j(E)$ for scales have
only one integer index. The fiber $J(y)$ of $H$ has zero diagonal
and edge $b_j(y)=2\sin(\phi_j)$ between $j-1$ and $j$.
Write $J=J(0)$. The normalized trace $\tau$ of a polynomial extracts
the coefficient of $W(0,0)$. It is the integrated $00$ entry, and
$W(a,b)e_0$ are an orthonormal basis of the direct integral, where
$e_0$ denotes the constant section. Thus this is the tracial
representation, with commuting right multiplication available on
its $L^2$ space. We use bounded Borel calculus in its von Neumann
closure. The spectrum of each fiber is the same, by covariance,
density of the rotation and norm continuity.

One has $UV=\e^{2\ii\theta}VU$. In the physical representation take
$U=S$ and $V e_j=\e^{-2\pi\ii(x+j\alpha)}e_j$. The phase-averaged
$00$ entry of $U^mV^n$ is zero unless $m=n=0$, in both representations.
Indeed in the sine representation the site and phase indices are
$m+n,m-n$. Consequently the two phase-averaged measures have identical
moments and are equal by compact support. In either representation
the support is the common fiber spectrum. A nonnegative continuous
spectral test of zero average has zero diagonal at every site in
every fiber, so vanishes. This proves the assertions about $K_\alpha$
and $\nu$, the law of $H$ under $\tau$. The same argument applied
to powers of $D^*D$ shows that the norm of any polynomial $D$ in
$U,V$ agrees between the representations. We write $K=K_\alpha$
and $\av{f}=\int f\dd\nu$. At a fixed energy the physical whole-line
eigenspace has dimension at most two by the recurrence. Summing the
diagonal of its projection over many sites, then averaging, shows
that $\nu$ has no atoms.

The involution $\Phi$ and the rotation $\cF$ will act on the
\emph{larger} algebra of $S,M$. For $c=\ii\e^{-\ii\theta/2}$ put
\[
 \cF(M)=cS,\qquad \cF(S)=cM^{-1},\qquad
 \Phi=\cF^2,\qquad
 \Phi(S)=-S^{-1},\quad\Phi(M)=\e^{-\ii\theta}M^{-1}.
\]
They fix $H$, preserve the trace and act by phased permutations of
the orthonormal Weyl basis, hence extend to spatial automorphisms.

\subsection{A cut and the sine polynomials}
Set $u_{-1}=0$, $u_0=1$ and
\begin{equation}\label{eq:rec}
          s_{j+1}u_{j+1}(E)+s_j u_{j-1}(E)=E u_j(E)
                    \qquad(j\ge0).
\end{equation}
Extension by zero to negative indices solves the whole-line equation
for $J$. Indeed $s_0=0$. Define the measure $\mu$ by the spectral
measure at $e_0$ for $J$, supported on $K$. The identity
$u_j(J)e_0=e_j$ gives orthonormality. The same holds on $J_q$
for $j<q$ with $\mu_q=\sum_i h_i\delta_{x_i}$, where $x_i$ are
its eigenvalues. The polynomial $P_j=d_j u_j$ below is the monic
characteristic polynomial of the first $j$ sites.

Put $d_0=1$, $d_j=\prod_{h=1}^j s_h$, and define the monic polynomials
\[
 P_0=1,\quad P_1(E)=E,\quad
 P_{j+1}(E)=E P_j(E)-s_j^2P_{j-1}(E).
\]
With $C_{n,k}=d_n/(d_kd_{n-k})$ and
$G_n(x)=\prod_{h=1}^n 2\sin(x+h\theta)$, we use the signed-sine
identities from \cite[Lemma 6.2 and (6.31)]{LY}. We include a
derivation to fix signs.
\begin{lemma}\label{lem:bin}
For $n\ge0$, with $w=x+(n+1)\theta/2$,
\begin{align}
 P_n(J(x))e_j&=\sum_{k=0}^n C_{n,k}
                G_n(x+(j-k)\theta)e_{j+n-2k},\label{eq:poly}\\
 G_n(x)&=\ii^{-n}\sum_{k=0}^n(-1)^k C_{n,k}\e^{\ii(n-2k)w}.
                 \label{eq:prod}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{eq:poly} induct in the recurrence. At displacement
$n+1-2k$ for $1\le k\le n$, the two terms from $JP_n$ and the
one from $s_n^2 P_{n-1}$ have the common product of edges from
$j+2-k$ through $j+n-k$. After factoring it out and using the
ratios of the $C_{n,k}$, the remaining identity, with $x'=x+j\theta$,
$a=k\theta$ and $b=(n+1-k)\theta$, is
\begin{align*}
 \sin(a+b)\sin(x'+\theta-a)\sin(x'+b)
  ={}&\sin b\sin(x'+b-a)\sin(x'+\theta-a)\\
     &+\sin a\sin(x'+\theta+b-a)\sin(x'+b)\\
     &-\sin a\sin b\sin(a+b-\theta).
\end{align*}
Subtract the first term on the right, use
$\sin(a+b)\sin(x'+b)-\sin b\sin(x'+b-a)=\sin a\sin(x'+2b)$,
and apply the product-to-sum formula. The two extreme displacements
have a unique path, and the cases $n=0,1$ are immediate.
For \eqref{eq:prod} expand the sines in exponentials, using
\[
 \prod_{h=1}^n(1-X\e^{\ii(2h-1-n)\theta})
       =\sum_{k=0}^n(-1)^k C_{n,k} X^k .
\]
The latter follows by induction, adding the last factor and shifting
the others by $-\theta$, with
$\e^{-\ii k\theta}s_{n-k}+\e^{\ii(n-k)\theta}s_k=s_n$.
\end{proof}

We use $\dn{x}$ for distance to an integer. For $p=p_n$, $q=q_n$, $Q=q_{n+1}$ and $a=a_{n+1}$ use
$\Delta=q\theta-\pi p$. Continued fractions give
\begin{equation}\label{eq:best}
 |\Delta|\le\frac{\pi}Q\le\frac{\pi}{aq},\qquad
 \min_{1\le j<q}\dn{j\alpha}>\frac1{2q}.
\end{equation}

\section{Uniform bounds on a finite continued fraction segment}
\label{sec:arith}
Use a large integer $N$ and a fixed $D\ge2$. Put $L=\log(2N)$.
For a segment up to index $N$ suppose
\begin{equation}\label{eq:digits}
                  \max_{1\le i\le N+30} a_i\le 2 N^D.
\end{equation}
We use the same estimates for shorter segments with the same $N$,
provided there are at least 20 further controlled digits.
The constant $C$ may change from one occurrence to another and depend
on $D$. We write $X\lesN Y$ for $X\le N^C Y$, and $X\asN Y$ for
two such inequalities. These factors will be paid once per block,
not once per digit. For a denominator $q$ up to the end of the segment,
\begin{equation}\label{eq:sep}
 \log(2q)\le C N L,\qquad h\dn{h\alpha}\ge c N^{-D}
                      \quad(1\le h\le 100 q).
\end{equation}
This follows from best approximation at consecutive denominators
and at least Fibonacci growth. On an orbit segment of length
$\le 20q$ the sum of reciprocal absolute sines, omitting a point
nearest to a zero, is $\lesN q$ by separation.
For an initial segment of positive indices no omission is needed.

\subsection{Products and prefixes}
Let $\beta$ be an inverse of $p$ modulo $q$, divided by $q$,
where $p/q$ is the convergent and $q\ge2$. For any interval of
$H\le q$ consecutive integers the rotation by $\beta$ has counting
error on circular intervals at most $C N^D\log(2H)$.
Indeed $\beta$ is, up to sign modulo one, the reversed fraction
$[0;a_j,\ldots,a_1]$ for $q=q_j$. At a denominator of this fraction
the orbit is within one grid spacing of a translated grid, and
greedy subtraction of denominators gives the assertion. The same
error times the variation works for a function of bounded variation
against its mean. Thus for any such function $f$ of bounded norm
and variation, uniformly in the cutoff $R\le q/2$,
\begin{equation}\label{eq:cancel}
 \left|\sum_{1\le h\le R}\frac{\pi}{q}\cot(\pi h/q)
        (f(\{h\beta\})-f(\{-h\beta\}))\right|\le C L .
\end{equation}
Through $N^{2D+2}$ use absolute values. Above this threshold,
summation by parts on dyadic intervals starting at $H$ costs
$O(N^D\log(2H)/H)$.

For $|z|\le C_0/q$ in the complex plane, put
$A_m(z)=\prod_{h=1}^m b_h(z)/s_h$. Then
\begin{equation}\label{eq:prodBd}
 \|G_q\|_\infty\lesN1,\qquad |d_{q-1}|\asN q,\qquad
 \max_{m<q}|A_m(z)|+\max_{k<q}|C_{q-1,k}|\lesN1 .
\end{equation}
The first norm is on real arguments. If the nonempty list of shifted
sines in a prefix product has minimum modulus $\ge N^{-C_1}/q$,
the absolute value of that product of ratios is also $\gtrsim N^{-C}$.
Likewise $|G_q(y)|\gtrsim N^{-C}$ for real $y$ if every sine
in the product has that lower bound. The constants can depend on
$C_0,C_1$.

Here are details. Compare $G_q(y)$ to a rational grid, writing
$qy/\pi=B+v$ with $B$ integral and $|v|\le1/2$. Let $h_r\in[1,q]$
satisfy $B+p h_r\equiv r\bmod q$, with $r$ signed.
The angle modulo $\pi$ is
$\pi r/q+\pi v/q+(h_r/q)\Delta$. For $|r|>10$ the logarithm of
the absolute ratio to $2|\sin(\pi r/q)|$ equals
\[
       (\pi v/q+(h_r/q)\Delta)\cot(\pi r/q)+O(r^{-2}).
\]
Pair opposite residues. The first part cancels and $h_r/q$ is
a translated sawtooth evaluated at $\{r\beta\}$. By \eqref{eq:cancel}
the sum is $O(L)$. The small nonzero ratios have a uniform upper
bound, and a lower bound $N^{-C}$ under the stated condition.
The zero residue contributes at most $C/q$ and the remaining
rational product equals $q$. This gives both assertions for $G_q$.

For $d_{q-1}$ take $y=0$ and omit the zero residue. For prefixes,
the restriction to the initial segment adds a single interval
indicator to the sawtooth. The expansion with an extra $z$ uses
the real part in the linear term, and a fixed larger list of
exceptional residues depending on $C_0$. Apply \eqref{eq:cancel}
with the indicator as needed. This proves the statements for
$A_m(z)$ and for $C_{q-1,k}$ by
$|C_{q-1,k}|=|\prod_{h=1}^k s_{q-h}/s_h|=|A_k(-\Delta)|$.
The case $q=1$ follows directly, as do bounded small denominators.

\subsection{Endpoint polynomials}
\begin{lemma}\label{lem:end}
For $q=q_j$, $Q=q_{j+1}$, $a=a_{j+1}$, we have
\begin{equation}\label{eq:end}
  \|u_q\|_K+\|u_{q-1}\|_K\lesN1,\qquad
  \max_{1\le h\le a}\big(\|u_{hq}\|_K+\|u_{hq-1}\|_K\big)
             \le N^{Ca}.
\end{equation}
Here and below $\|\cdot\|_K$ is the supremum on $K$.
\end{lemma}
\begin{proof}
Let $r=h q$, $h\le a$. Each complete $q$-block in a prefix
of $d_r$ has product with modulus between $N^{-C}$ and $N^C$
by \eqref{eq:sep} at $Q$ and \eqref{eq:prodBd}.
For a denominator $d_k d_{r-k}$ of the normalized expansion
\eqref{eq:poly} first split off the initial remainders modulo $q$,
then the complete blocks. If the remainders are nonzero they are
$l,q-l$ and
\[
       \frac1{|d_l d_{q-l}|}
           =\frac{|C_{q-1,l-1}|}{|s_l d_{q-1}|}\lesN\frac1{q|s_l|}.
\]
For $d_k d_{r-1-k}$ the remainders instead add to $q-1$, giving
a bound $N^C/q$ for their reciprocal product. The numerator $G_r$
is at most $N^{Ch}$. For $G_{r-1}(v)$ one has the bound
$C N^{Ch}\min(r,|2\sin(v+r\theta)|^{-1})$ by deleting the last factor
and applying the trigonometric Bernstein inequality to $G_r$ at
a zero of this factor. In any row or column the last angles follow
an orbit segment of length $r$, possibly reversed. By separation
at $Q$ the sum of the minima is $\lesN q$ since $Q/q\le 1+2N^D$.
For $u_r$ sum the reciprocal remainder bounds over $k$ using the
same separation and at most $h+1$ copies of each remainder.
Thus absolute row and column sums are at most $N^{Ch}$ for both
polynomials, which suffices at every $h$, including $h=1$.
\end{proof}

\section{Solution windows, sampling and uniform growth}\label{sec:windows}
Let $u^{[l]}=(u_0,\ldots,u_{l-1})^t$. Transpose is used even
at complex angles. Intervals of site indices are intersected with
$\Z$.
\subsection{An inverse from a conserved quantity}
We give a proof of the finite inverse used below, related to
\cite[Lemma 6.5]{QW}. Its role is to control a forward solution without
placing a lower bound on every edge on the backward half of its window.

On the window $\win l\cap\Z$ use the $2l$-by-$2l$ matrix $T_l(y)$
with successive groups of columns
\begin{equation}\label{eq:T}
 u_i(J(y))e_0,\qquad u_i(J(y))e_{-1},\qquad 0\le i<l.
\end{equation}
All these columns are supported in the window. For any solution $\psi$
of the equation at the interior sites $-l+1,\ldots,l-2$ one has
\begin{equation}\label{eq:analysis}
 T_l(y)^t\psi|_{\win l}
    =\col{\psi_0 u^{[l]}(E)\\ \psi_{-1}u^{[l]}(E)} .
\end{equation}
Indeed a polynomial of degree at most $l-1$, evaluated at site $0$ or $-1$,
uses the eigenvalue equation only at those interior sites.

\begin{lemma}\label{lem:kernel}
Define a skew matrix, first entry by entry at a generic angle, by
\[
 K_{ij}(y)=
 \begin{cases}
 (-1)^{(i-j-1)/2}\, b_0(y)/b_{(i+j+1)/2}(y),& i-j\text{ odd},\\
 0,&i-j\text{ even}.
 \end{cases}
\]
If $b_j(y)\ne0$ for $1\le |j|<l$, then, with $K_l$ its compression
and $\mathcal J=\left(\begin{smallmatrix}0&I_l\\-I_l&0\end{smallmatrix}\right)$,
\begin{equation}\label{eq:inverse}
 T_l^t K_l T_l=\mathcal J,\qquad T_l^{-t}=K_l T_l\mathcal J^{-1}.
\end{equation}
We take $b_0/b_0=1$.
\end{lemma}
\begin{proof}
Formally $J(y)K=KJ(y)$, involving only finite sums in each entry. When
$i-j$ is odd both sides vanish. For $i-j=2m$ put $a=(i+j)/2$.
The required equality is
$(b_{i+1}+b_{j+1})/b_{a+1}=(b_i+b_j)/b_a$, both equal to
$2\cos(m\theta)$. For a polynomial $p$ write $D(y)=p(J(y))K(y)$.
Both $D$ and $J(y)D$ are skew. Vanishing of the $aa$ entry of the latter
gives $b_a D_{a,a-1}=b_{a+1}D_{a+1,a}$. By translating the kernel one has
\[
 b_a(y)D(y)_{a,a-1}=b_0(y)D(y+a\theta)_{0,-1}.
\]
Thus $D(y)_{0,-1}$ is invariant under irrational rotation. It is a
meromorphic function of $y$, periodic on the real line, and is constant
on a dense real orbit avoiding all singularities. Hence it is constant.
As $y\to0$, $K(y)e_{-1}$ tends coordinatewise to $e_0$. The constant is
$\int p\,\dd\mu$. For $p=u_i u_j$ this gives $\delta_{ij}$.
Move the polynomials through $K$ in the bilinear form on the columns
in \eqref{eq:T}. The equal-center entries vanish by skewness, and the
other two blocks are $I_l,-I_l$. This gives \eqref{eq:inverse}.
No bound on the full matrix $K$ is used. Analytic continuation of the
finite identity only requires nonvanishing of the displayed finite
list of edges, since for opposite parities the index $(i+j+1)/2$
has absolute value at most $l-1$.
\end{proof}

\subsection{Small angles and a second solution}

Let $R_l=\sum_{h=1}^{l-1}|s_h|^{-1}$. The solution $v$ of the
second kind is determined by $v_0=0$, $v_1=1/s_1$ and the recurrence
at $j\ge1$. We never impose the homogeneous equation on $v$ at $0$.

\begin{lemma}\label{lem:small}
If $|y|\le1$ and $|y|R_l\le c$ for a sufficiently small absolute $c$,
then, also for complex $y$,
\begin{equation}\label{eq:small}
 \|T_l(y)-T_l(0)\|+\|T_l(y)^{-t}-T_l(0)\|\le C |y|R_l.
\end{equation}
In particular, for arbitrary fixed initial data, the local solution
is analytic in that disk and satisfies
\begin{equation}\label{eq:window}
 \|\psi|_{\win l}\|\asymp
       (|\psi_0|^2+|\psi_{-1}|^2)^{1/2}\sqrt{S_l(E)} .
\end{equation}
At $y=0$ one has
$\|v^{[l]}(E)\|\le C R_l\sqrt{S_l(E)}$.
\end{lemma}
\begin{proof}
The columns of $T_l(0)$ are $e_j$ and $(-1)^j e_{-1-j}$, $0\le j<l$.
Set $A_j(y)=\prod_{h=1}^j b_h(y)/s_h$. In column $j$ of the first
group, row $j-2k$ has coefficient
\begin{equation}\label{eq:Tentries}
 \begin{cases}
 A_j(y),&k=0,\\
 (-1)^{k-1} b_0(y) A_{k-1}(-y) A_{j-k}(y)/s_k,&1\le k\le j .
 \end{cases}
\end{equation}
This follows from \eqref{eq:poly}. The second group is obtained by
reflection $i\mapsto-1-i$, changing $y$ to $-y$ and multiplying column
$j$ by $(-1)^j$. Since $|A_j(y)-1|\le \exp(C|y|R_l)-1$, sum the operator
norms of the partial diagonals indexed by $k$. The first bound follows,
and inversion by a Neumann series gives the second one. Equation
\eqref{eq:analysis} gives \eqref{eq:window}. All noncentral edges used
to solve the recurrence are nonzero. For the final assertion use data
$(\psi_0,\psi_{-1})=(0,1)$. The positive part, including site zero,
is $-b_0(y)$ times the second solution with edges $b_j(y)$.
Its norm is bounded by $C |y|R_l\sqrt{S_l}$ by \eqref{eq:small}.
Divide by $|b_0(y)|$ and let $y\to0$.
\end{proof}

\subsection{Cutting a long interval}
For $|y|\le C_0/q$, $l\le q$, equations \eqref{eq:Tentries},
\eqref{eq:prodBd} and separation give $\|T_l(y)\|\lesN1$. In particular
\begin{equation}\label{eq:sample}
 S_l(E)(|\psi_0|^2+|\psi_{-1}|^2)
       \lesN \|\psi|_{\win l}\|^2 .
\end{equation}
If $|b_j(y)|\ge N^{-C_1}/q$ for $1\le j<l$, then conversely
\begin{equation}\label{eq:forward-window}
    \|\psi|_{[0,l)}\|^2\lesN S_l(E)(|\psi_0|^2+|\psi_{-1}|^2).
\end{equation}
For the latter, the forward solution with the given central data is
analytic in the angle while the listed edges stay nonzero. Take a
circle around the given angle of radius $\asN 1/q$ small enough to
preserve half the lower bounds throughout the disk. We can arrange
that the distance on the circle from every backward zero is at least
$N^{-C_2}/q$. Indeed these zeros are separated by $\pi/(2q)$ and,
among radii from half the allowed radius to the full radius, at
most one zero needs to be avoided. Here we consider real centers.
On the circle the absolute row and column sums of $K_l$ are
$\lesN 1$, by separation in each of the two lists of indices and
$|b_0|\le C/q$. Equation \eqref{eq:inverse} therefore bounds the
norm of the inverse by $N^C$. The maximum principle on the forward
entries as a vector gives \eqref{eq:forward-window}. No backward
equations need be assumed for this estimate. An integral multiple
of $\pi$ added to $y$ can be removed by alternating signs.

At the center $q$ use \eqref{eq:end} and \eqref{eq:forward-window}
with $l=q$, since the forward edges are covered by \eqref{eq:sep}.
Repeating on blocks starting at $h q$, $1\le h\le a$,
using \eqref{eq:sep} at $Q$ and $|h\Delta|\le\pi/q$, gives
\begin{equation}\label{eq:step}
 S_{2q}(E)\lesN S_q(E),\qquad
  0\le \log(W_{j+1}(E)/W_j(E))\le C a_{j+1} L
                 \quad(q=q_j,\ E\in K).
\end{equation}
We only take the second inequality when both indices are in the
controlled segment. The first uses a fixed extra number of digits.

Let $q=q_i$, $T=q_j$, $i<j$, and let $\cR$ be the integers
$0\le r\le T$ with $\dn{r\alpha}\le c_0/q$,
$1.9\le c_0\le2.1$. Write
\[
 D_r(E)=u_r(E)^2+u_{r-1}(E)^2,\qquad
 D_{i,j}(E)=\sum_{r\in\cR}D_r(E) .
\]
The two subscripts on $D_{i,j}$ indicate an interval of digits.
The sum includes $D_0=1$. We have
\begin{equation}\label{eq:cuts}
    D_{i,j}(E)\asN S_T(E)/S_q(E)\qquad(E\in K).
\end{equation}
Indeed the endpoints are cuts. Any $q$ successive sites contain a cut,
by comparison with a grid of mesh $1/q$, and only a bounded number,
by separation. Between adjacent cuts use \eqref{eq:forward-window}
from the left, since interior points have distance $>1.9/q$ from
an integer. For the other direction use \eqref{eq:sample} with $l=q$
at every cut and add. These windows overlap a bounded number of
times. Their total mass is bounded by $C S_{2T}\lesN S_T$.
In particular every polynomial $u_r,u_{r-1}$ used in this sum
has norm on $K$ at most $\exp(C N^{D+1} L)$, by \eqref{eq:step}.

\subsection{Gain over consecutive levels}
\begin{lemma}\label{lem:gain}
On the controlled segment, with absolute $c>0$ after increasing
the threshold for $N$ depending on $D$,
\begin{equation}\label{eq:gain}
     S_{q_j}(E)/S_{q_i}(E)\ge c\exp(c(j-i)/L)
                    \qquad(j\ge i,\ E\in\R).
\end{equation}
\end{lemma}
\begin{proof}
First let $2l\le q$ and $|\Delta|R_{2l+1}$ be sufficiently small.
Use the interval $I=[q-l,q+l)$. Apply \eqref{eq:window} to both
solutions at the cut $q$ and use their Wronskian to obtain
\[
        S_l(E)\le C|s_q|\|u|_I\|\|v|_I\|.
\]
We claim $|s_q|\|v|_I\|\le C\sqrt{S_{q+l}}$. We use the formula
of \cite[Lemma 3.1]{QW}
\[
      v_i=\sum_{\substack{0\le h<i\\ i-h\ {\rm odd}}}
         \frac{(-1)^{(i-h-1)/2}}{s_{(i+h+1)/2}}\,u_h .
\]
It also follows by differentiating \eqref{eq:analysis} at zero
with central data $(0,1)$ in the proof of Lemma~\ref{lem:small},
using \eqref{eq:Tentries}. For $h\ge q-l$, a fixed row or column
sees each denominator index at most once, in $[q-l+1,q+l-1]$.
The index $q$ costs one after multiplication by $|s_q|$.
The others use $|s_{q\pm d}|\ge|s_d|/2$ and cost a bounded sum.

For $0\le h<q-l$ the condition $h<i$ is automatic. Split by parity,
and absorb the signs into row and column factors. These are full
rectangles of the kernel $1/(2\sin(x_i-y_h))$, with nodes
$x_i=i\theta/2$, $y_h=-(h+1)\theta/2$. Within and between the
two lists all nodes are separated modulo $\pi$ by $c/q$.
For the cross differences use $1\le(i+h+1)/2<q$.
The operator norm is at most $Cq$. To check this, add $\ii/q$ to
the argument of the sine. The kernel difference is bounded by
$C/q$ times the inverse square distance to $\pi\Z$, hence has
row and column sums $O(q)$. The regularized reciprocal sine is
\[
       -2\ii\sum_{k\ge0}\e^{-(2k+1)/q}
                         \e^{\ii(2k+1)(x_i-y_h)} .
\]
On any interval of $q$ frequencies the sampling matrix at either
list has norm $O(\sqrt q)$. After shifting frequencies, apply the
mean and the variation of the squared trigonometric polynomial on
disjoint arcs of length $c/q$ at the nodes, using Parseval for the
polynomial and its derivative. The resulting block norms sum to
$O(q)$. Since $q|s_q|\le 2\pi$, this proves the claim.

Thus $S_l\le C\sqrt{S_{q+l}-S_l}\sqrt{S_{q+l}}$, so that
$S_{q+l}\ge(1+c)S_l$. For each index $h$ with at least
$B=\lceil C_0 L\rceil$ predecessors, use $q=q_h$ and
$l=\lfloor q_{h-B}/4\rfloor$ when positive.
By separation $R_{2l+1}\le C q_{h-B}\log(2q_{h-B})$.
Fibonacci growth and \eqref{eq:sep} ensure the required smallness.
Starting $B+10$ levels after $i$, take every $(B+10)$th index up
to $j-2$. Each new short length dominates the previous long length
and the first one dominates $q_i$. This gives \eqref{eq:gain}.
\end{proof}

\section{The two measures at a denominator}\label{sec:weights}
\subsection{Variation of the endpoint vector}
At a convergent
denominator $q$ put $l_q=2+\log q$. Separation implies
\[
               A_q=\sum_{j=1}^{q-1}|s_j|^{-1}\le Cq l_q .
\]
We allow a terminal fractional weight in a vector norm on the first
$m$ entries, $1\le m\le q$. Write $\|u(E)\|_m^2=S_m(E)$, with the
last squared entry multiplied by $m-\lfloor m\rfloor$ when $m$ is
nonintegral, in addition to the first $\lfloor m\rfloor$ full entries.

\begin{lemma}\label{lem:vari}
Let $v_0=0,v_1=1/s_1$, continued by the same recurrence at $j\ge1$.
Then $\|v(E)\|_m\le C q l_q\|u(E)\|_m$. For $E$ real, $z$ complex,
\begin{equation}\label{eq:vari}
 \|u(z)-u(E)\|_m\le
   C |z-E| q l_q S_m(E)\|u(z)\|_m .
\end{equation}
The same polynomial vectors based at the shifted coefficients
$b_j(y)$, with left initial values $(u_{-1},u_0)=(0,1)$ and
$(v_0,v_1)=(0,1/b_1(y))$, have a change-of-basis matrix for
the first solution within $C|y| A_q$ of the identity in operator
norm on $q$ entries, if $|y|q l_q$ is small.
\end{lemma}
\begin{proof}
Use the interval $[-q,q)$ and the coordinates $e_j$ and
$(-1)^j e_{-1-j}$, $0\le j<q$. In these coordinates form the matrix $T_y$ of the
columns $u_j(J(y))e_0$ and $u_j(J(y))e_{-1}$, grouped by their
starting site. Then $T_0=I$.
By \eqref{eq:poly} the positive column $j$, at site $j-2k$,
has coefficient, up to the fixed output sign,
\[
       \frac{\prod_{r=1-k}^0 b_r(y)}{d_k}
       \frac{\prod_{r=1}^{j-k} b_r(y)}{d_{j-k}} .
\]
At $k=0$ its difference from 1 is $\le \e^{2|y|A_q}-1$.
For $k>0$ the bound is $2|y|\e^{4|y|A_q}/|s_k|$.
Each $k$ gives a partial translation. Reflection and alternating
signs give the negative columns with $-y$. Thus the column
matrix $T_y$ differs from the identity by $O(|y|A_q)$.

A solution with central data $\psi_0,\psi_{-1}$ in these signed
coordinates has right vector
$\psi_0 u(E;y)-b_0(y)\psi_{-1} v(E;y)$ and left vector
$\psi_{-1}u(E;-y)-b_0(y)\psi_0 v(E;-y)$, where $u(E;y),v(E;y)$
are the shifted solutions. Indeed the reflected internal bonds are
$-b_j(-y)$ before applying alternating signs, and the central bond
is unchanged. In what follows only the upper row of the block
inverse is needed. Applying $T_y^t$ to the signed solution gives
$(\psi_0 u(E),\psi_{-1}u(E))$, by the polynomial recurrence on
the window. Hence the first block row of $(T_y^t)^{-1}$ maps
these two inputs to the displayed right vector. Both central
data are free and $u(E)$ spans as $E$ varies. The inverse differs
from the identity by $O(|y|A_q)$. The off-diagonal block, divided
by $b_0(y)$ and passed to the limit, gives the bound for $v(E)$.
The basis matrices are lower triangular, so the bound holds on
each initial segment, and interpolation of squared norms gives
the fractional version.

The variation kernel is
$G_{ij}=(v_i(E)u_j(E)-u_i(E)v_j(E))\one_{i>j}$.
The Wronskian gives $u(z)-u(E)=(z-E)G u(z)$.
Its Hilbert--Schmidt bound on the segment is
$2\|u(E)\|_m\|v(E)\|_m$. For a partial last entry only the output
weight is needed. This proves \eqref{eq:vari}.
\end{proof}

\begin{cor}\label{cor:balls}
For $\lambda=\mu$ or $\mu_q$, every real $E$ and $h>0$,
\begin{equation}\label{eq:mu}
         \lambda(B(E,h))\le C(S_q(E)^{-1}+q l_q h).
\end{equation}
For the eigenvalues $x_i$ of $J_q$, if $R=(q S_q(E))^{-1}$,
\begin{align}
 \#\{i:|x_i-E|\le h\}&\le 1+C l_q^2(h/R)^2,\label{eq:nodecount}\\
 \sum_{i\ne i_*}|x_i-E|^{-1}&\le C l_q^2/R,\label{eq:nodeinv}
\end{align}
where $i_*$ is any closest index.
\end{cor}
\begin{proof}
For $q l_q h$ small choose a fractional length $m$ with
$S_m(E)=\min(S_q(E),c/(q l_q h))$. By \eqref{eq:vari} the weighted
inner product of $u(E),u(F)$ on this segment is at least $S_m(E)/2$
for $F\in B(E,h)$. Its squared integral in $F$ is at most $S_m(E)$
by orthonormality, proving \eqref{eq:mu}. Larger $h$ is immediate.
For $E$ off the finite spectrum the difference
$(J_q-E)^{-1}-G$ has range in the span of $u(E)$ by the recurrence.
Besides the Hilbert--Schmidt estimate $C l_q/R$, the trace norm of
$G$ is at most $C l_q^2/R$. To see this, truncate the rank-two
matrix $vu^t-uv^t$ to its strict lower triangle by averaging conjugation
with $\operatorname{diag}(\e^{\ii jx})$ against a one-sided Dirichlet
kernel of length $q-1$. Its normalized $L^1$ norm is $O(l_q)$
by the geometric sum. Rank-one interlacing for singular values and
continuity give both estimates.
\end{proof}

\subsection{Counting at one phase}

\begin{lemma}\label{lem:count}
For every interval $I\subset\R$,
\begin{equation}\label{eq:count}
         |q\nu(I)-\#\{i:x_i\in I\}|\le C l_q .
\end{equation}
In particular $\nu(B(E,h))\le C(l_q+l_q^2(h/R)^2)/q$ for real $E$.
\end{lemma}
\begin{proof}
With phase $x=y/\pi$ use the count $F_m(x)$ up to a fixed energy
for the first $m$ sites of $J(y)$. It has period one since a global
change of bond signs is a unitary conjugation. The rank of a cut
gives $|F_{m+n}(x)-F_m(x)-F_n(x+m\alpha)|\le 2$.
The circular variation is $O(m)$, uniformly in energy. Indeed
the characteristic determinant is a trigonometric polynomial in
$x$ of degree $\le m$, by the recursion with squared bonds.
The total change of count on the two sides of a zero, including
its point value, is at most twice the nullity, bounded in turn
by twice the order of vanishing. This last bound follows by
diagonalizing at the zero. Exceptional energies with identically
zero determinant follow by one-sided limits. Thus the dyadic
defects
\[
      \mathcal D_1=F_1,\qquad
      \mathcal D_{2m}(x)=F_{2m}(x)-F_m(x)-F_m(x+m\alpha)
\]
have variation at most $C m$ for an index $2m$ and are uniformly
bounded.

Translate the integer dyadic grid by a uniform integer in
$[0,2^k)$ with $2^k\ge q$. Partition $[0,q)$ into maximal grid
intervals contained there. At most two occur per scale. Concatenation
and then exact expansion within each dyadic tree gives, after
taking expectation,
\[
 F_q(x)=\sum_{\substack{m\le q\\m\text{ dyadic}}}
      \frac1m\sum_{j=0}^{q-m}\mathcal D_m(x+j\alpha)+O(l_q).
\]
Each possible interval occurs with probability $1/m$. Completing
each sum to $j=q-1$ costs $O(1)$ per scale. A sum over $q$ consecutive
points differs from $q$ times the integral of $\mathcal D_m$ by $O(m)$,
by comparison with the equally spaced grid, with displacement
less than $1/q$. Hence $F_q$ differs from its mean by $O(l_q)$.
The mean differs from $q$ times the distribution function of $\nu$
by at most 2, by concatenating many copies in expectation and
passing to the limit. The limit follows by testing polynomials
on the finite sections and using that $\nu$ has no atoms.
Taking a difference of counts proves the assertion, also for
one-sided conventions.
\end{proof}

\subsection{Positive tests at a chosen center}
In the next lemma let $\widetilde W_{j,k}=
\e^{-\pi\ii\alpha jk}U^j V^k$ and $\|D\|_2^2=\tau(D^*D)$.
\begin{lemma}[Finite frequency squares]\label{lem:square}
If $q$ is a convergent denominator and $D=\sum d_{jk}\widetilde W_{j,k}$ has
frequency support in a translate of $[-q,q]^2$, then
\[
       \|D\|^2\le C q\|D\|_2^2.
\]
If the support is in $[-m,m]^2$, one has
$\|D\|^2\le C(q+m)^2 q^{-1}\|D\|_2^2$.
\end{lemma}
\begin{proof}
Left multiplication by a Weyl unitary translates the frequencies.
Every $q$ consecutive points $x+n\alpha$ are separated on the
circle by at least $1/(2q)$, by best approximation. For a
trigonometric polynomial $f$ of degree $\le C_0q$ this gives
\begin{equation}\label{eq:sampling}
     \sum_{n\text{ in block}} |f(x+n\alpha)|^2
                 \le C_{C_0}q\int_\T |f|^2 .
\end{equation}
Use the mean and the variation of $|f|^2$ on disjoint arcs of
length $1/(3q)$ around these points. The total variation is at most
$2\|f\|_2\|f'\|_2$. For the centered square, the squared
Hilbert--Schmidt norm on such a block of input sites equals
\[
   \sum_{n\text{ in block}}\sum_j
   \left|\sum_{|k|\le q}d_{jk}\e^{-\pi\ii\alpha jk}
                       \e^{-2\pi\ii k(x+n\alpha)}\right|^2
       \le C q\sum_{j,k}|d_{jk}|^2 .
\]
There is at most triple overlap of the output blocks. The final
assertion follows by subdivision into $O((1+m/q)^2)$ squares,
the triangle inequality, and Cauchy--Schwarz.
\end{proof}

For real $E$ write
\begin{align}
 K_E(F)&=S_q(E)^{-1}\sum_{j<q}u_j(E)u_j(F),\qquad
                          R=1/(q S_q(E)),\label{eq:kernel}\\
 D_q(E,F)&=(F-E) S_q(E) K_E(F)\notag\\
         &=s_q(u_{q-1}(E)u_q(F)-u_q(E)u_{q-1}(F)).\label{eq:CD}
\end{align}

Uniformly under \eqref{eq:digits}, for $q=q_j$ in the segment,
\begin{equation}\label{eq:CDbounds}
 |K_E(F)|\lesN \min(1,R/|F-E|)\quad(E,F\in K),\qquad
 |K_E(F)-1|\le1/4\quad (|F-E|\le c R/l_q).
\end{equation}
Indeed $|D_q|\lesN 1/q$ on $K\times K$ by \eqref{eq:end}.
For the second estimate use \eqref{eq:vari}, also to obtain
$1/4\le S_q(F)/S_q(E)\le4$ on the same small ball.

\begin{lemma}\label{lem:tests}
For $E\in K$ and any fixed $0<c_0\le c$ in \eqref{eq:CDbounds}, let
$I=B(E,c_0 R/l_q)$. There are squares of real polynomials $Y^\pm$
of degree $\lesN q$ with
\begin{align*}
 \one_I\le Y^+,\qquad  0\le Y^-\le\one_I+\e^{-N^2}\quad
 &\text{on }K,\\
 \av{Y^+}\lesN 1/q,\qquad 1/q&\lesN\av{Y^-}.
\end{align*}
Thus $\nu(I)\asN1/q$. The lower bound also holds for a radius
$N^{-C_1}R$ with a loss exponent depending on $C_1$.
\end{lemma}
\begin{proof}
Use $Y^+=4K_E^4$. Its mean bound follows by \eqref{eq:CDbounds}
and Lemma~\ref{lem:count}, summing on dyadic annuli starting at $R$.
For the lower test put
\[
     Z(F)=(1-K_E(F))^2+((F-E)K_E(F)/R)^2 .
\]
This is zero at $E$, bounded by $B=N^C$ on $K$ and at least $h^2/2$
for $|F-E|\ge hR$, $0<h\le1$, by minimizing over $K_E(F)\in\R$.
Take $h=c_0/l_q$ or $h=N^{-C_1}$. Write $\cos v=1-Z/B$ and set
\[
  f(F)=m^{-2}\left|\sum_{i=0}^{m-1}\e^{\ii i v}\right|^2,\qquad
           m=\lceil C_2\sqrt B/h\rceil .
\]
It is a polynomial of degree at most $2qm$ by expansion in cosines.
On $K$, $0\le f\le1$, $f(E)=1$ and $f\le1/2$ outside the specified
ball by the geometric sum. Take $Y^-=f^{2k}$ with $k=\lceil N^2\rceil$.
Lemma~\ref{lem:square} applied to $f(H)^k$ gives
$\av{Y^-}\ge c/(q m^2 k^2)$, which dominates $4^{-k}$ by
\eqref{eq:sep}. This proves the assertions.
\end{proof}

\subsection{A distribution comparison}
Let $\mathcal N$ be the distribution function of $\nu$, so that
$\mathcal N_*\nu$ is uniform. For $t>0$ we claim
\begin{align}
 q\nu\{S_q^{-1}\ge t\}&\lesN\#\{i:h_i\ge N^{-C}t\},\label{eq:comp1}\\
 \#\{i:h_i\ge t\}&\lesN q\nu\{S_q^{-1}\ge N^{-C}t\}.\label{eq:comp2}
\end{align}
The quadrature $\mu_q$ is exact for $\mu$ through degree $2q-1$,
since reaching site $q$ and returning takes at least $2q$ steps.
By the Chebyshev--Markov--Stieltjes inequalities,
\[
        \sum_{k<i}h_k\le\mu((-\infty,x_i))
            \le\mu((-\infty,x_i])\le\sum_{k\le i}h_k.
\]
For the upper bound one may interpolate $\one_{k\le i}$ on the
nodes with zero derivative except at $x_i$, in degree $\le2q-2$.
When $i<q$ the derivative has the prescribed $q-1$ zeros and
$q-2$ intermediate zeros by Rolle's theorem. These are simple
and exhaust the degree. The interpolant decreases between $x_i$
and $x_{i+1}$, so every prescribed stationary node is a local
minimum, and the upper bound follows by integration. Use the
constant one when $i=q$, and reflect for the lower bound.
In particular, with infinite outer neighbors,
\[
 h_i\le\mu([x_{i-1},x_{i+1}]),\qquad
 \mu(I)\le\sum_{k\in I^+} h_k ,
\]
where $I^+$ indexes nodes in the interval $I$ and its two nearest
exterior neighbors when present. By \eqref{eq:count},
$|q\mathcal N(x_i)-i|\le C l_q$.

We have $\int K_E^2\dd\mu=1/S_q(E)$. By \eqref{eq:mu} and
\eqref{eq:CDbounds} the part at distance $>bR$ is at most
$N^{C_1}/(b S_q(E))$ for $b\ge1$, summing over dyadic annuli.
Hence for $b=N^{C_2}$ sufficiently large the ball has $\mu$-mass
$\ge N^{-C}/S_q(E)$. It contains at most $N^C$ nodes by
\eqref{eq:nodecount}. If $1/S_q(E)\ge t$ one of the corresponding
nodes, allowing the neighbors, satisfies $h_i\ge N^{-C}t$ and
$|\mathcal N(E)-i/q|\le N^C/q$. The latter follows from the count
on the interval between the node and $E$. Uniformity on the
distribution axis proves \eqref{eq:comp1}.

Conversely cover $K\cap[x_{i-1},x_{i+1}]$ by fivefold dilates of
disjoint balls as in Lemma~\ref{lem:tests}, taking a ball at each
candidate center before selection. There are at most $N^C$ selected
balls. Indeed their masses are $\ge N^{-C}/q$ and their images
under $\mathcal N$ are within $N^C/q$ of $i/q$, by \eqref{eq:count}.
Some fivefold ball has $\mu$-mass at least $N^{-C}h_i$.
By \eqref{eq:mu} this gives $1/S_q\ge N^{-C}h_i$ at its center
and, by \eqref{eq:vari}, throughout the undilated ball after changing
$C$. The overlap of the latter balls across $i$ is at most $N^C$,
again on the distribution axis. This proves \eqref{eq:comp2}.

For $0<s\le s_*$ integrate the two inequalities against
$s t^{s-1}\dd t$. The endpoint $s=0$ holds directly. In particular
for the whole segment
\begin{equation}\label{eq:XZ}
  Z_j(\alpha,s)=q_j\av{W_j^{-s}},\qquad
         |X_j(\alpha,s)-\log Z_j(\alpha,s)|\le C_{s_*}L.
\end{equation}

\section{A relative bound for short translations}\label{sec:pair}
We first give the algebra and state a single-scale estimate. Its
parameters can vary from block to block. The one-dimensional part
of the proof is in Section~\ref{sec:axis}. Section~\ref{sec:columns}
handles columns of noncommutative polynomials.
\subsection{Two components and an addition law}

\begin{lemma}\label{lem:edge}
For $Se_j=e_{j+1}$, an arbitrary sequence $f$, $r\ge1$ and $l\in\Z$ put
\[
 H^l=u_r(J(y))S^l f,\qquad G^l=u_{r-1}(J(y))S^l f .
\]
Writing $b_j=b_j(y)$, one has for every $j$
\begin{equation}\label{eq:scattering}
 b_{j-r}\col{H^{l+1}_j\\ G^{l+1}_{j-1}}
   =\begin{pmatrix} b_j&-s_r\\s_r&-b_j\end{pmatrix}
     \col{H^l_{j-1}\\G^l_j}.
\end{equation}
The reverse identity interchanges the columns and replaces $b_{j-r}$
by $b_{j+r}$, leaving the matrix unchanged.
\end{lemma}
\begin{proof}
The only addition law needed is
\begin{equation}\label{eq:add}
 b_{j-n}b_{j+n}=b_j^2-s_n^2,
\end{equation}
which follows from the sine product formula even for complex $y$.
Let $X_n=u_n(J(y))S^l f$, $Y_n=u_n(J(y))S^{l+1} f$ and
$X_{-1}=Y_{-1}=0$. We show simultaneously
\begin{align}
 b_{j-n}Y_n(j)&=b_jX_n(j-1)-s_n X_{n-1}(j),\label{eq:ind1}\\
 b_{j+n}X_n(j-1)&=b_jY_n(j)-s_n Y_{n-1}(j-1).\label{eq:ind2}
\end{align}
The case $n=0$ follows by shifting. Having both equations at $n$, put
$m=n+1$. Apply \eqref{eq:ind1} at $j-1$ and \eqref{eq:ind2} at $j+1$
in the three-term recurrences. This gives
\begin{align}
 s_m X_m(j-1)&=b_j X_n(j)+b_{j-m}Y_n(j-1),\label{eq:rise1}\\
 s_m Y_m(j)&=b_j Y_n(j-1)+b_{j+m}X_n(j).\label{eq:rise2}
\end{align}
Multiply \eqref{eq:rise1} by $b_j$ and subtract $b_{j-m}$ times
\eqref{eq:rise2}. The result on the right is $s_m^2 X_n(j)$ by
\eqref{eq:add}. Divide by $s_m\ne0$. This gives \eqref{eq:ind1} at
$m$. Exchanging the equations and using $b_{j+m}$ gives \eqref{eq:ind2}.
The two identities of the lemma are the two rows from
\eqref{eq:ind1}, \eqref{eq:rise1} and the two from
\eqref{eq:ind2}, \eqref{eq:rise2}, respectively. In particular the
identities hold at zeros of the factors on the left.
\end{proof}

\subsection{The estimate}
In Sections~\ref{sec:pair}--\ref{sec:columns} let $q,T$ be convergent
denominators with $q\le T$. Take a positive integer $r\le T$ with
$\dn{r\alpha}\le3/q$. Let $P$ be its nearest integer label,
$\epsilon=(-1)^P$, and put
\[
         A=u_r(H),\quad B=u_{r-1}(H),\quad d_E=\sqrt{D_r(E)} .
\]
Suppose that
\begin{equation}\label{eq:gamma}
 \begin{gathered}
 \Gamma\ge2+\log(2+\log(2T)),\qquad T\le q\e^\Gamma,\qquad
 h\dn{h\alpha}\ge\e^{-\Gamma}\quad (1\le h\le20T),\\
   1\le m\le q\e^{-C_0\Gamma},\qquad
   d=(qm)^{-1/2},\qquad
   U_0=\lfloor c_2\e^{-2\Gamma}/d\rfloor .
 \end{gathered}
\end{equation}
Take $c_2>0$ a sufficiently small absolute constant, and $C_0$ sufficiently large. Write $\chi$ for
the automorphism multiplying both $M$ and $S$ by $\epsilon$.
For a finite column $T_*=(T_j)$ set
$\colnorm{T_*}=\|\sum T_j^*T_j\|^{1/2}$. Its half-width is at most $m$
if all entries are supported on $W(a,b)$, $|a|,|b|\le m$.
Write $f\to E$ for unit vectors with $\|(H-E)f\|\to0$ in the
tracial representation. The resulting upper limit of $\|Df\|$ for
an operator $D$ is denoted by $\np{D}$. It equals
$\lim_{h\downarrow0}\|D\one_{(E-h,E+h)}(H)\|$ by the spectral theorem.
For any fixed polynomial $p$, $(p(H)-p(E))f\to0$.

\begin{prop}[Relative scattering]\label{prop:relative}
For every such column and every $E\in K$,
\begin{align}
 &\limsup_{f\to E}
 \left(\sum_j\|(A T_j-\chi(T_j)A)f\|^2+
             \sum_j\|(B T_j-\chi\Phi(T_j)B)f\|^2\right)^{1/2}
                 \notag\\
 &\hspace{18mm}\le
     \e^{C\Gamma}
       \left(\sqrt{m/q}+\sqrt{S_{20m}(E)/S_{U_0}(E)}\right)
                     d_E\colnorm{T_*} .\label{eq:relative}
\end{align}
All parameters are fixed in the upper limit.
\end{prop}
In particular the right side uses only the value of the pair of
polynomials at the input energy. Their supremum norms on the spectrum
can be much larger.

\subsection{Normalized amplitudes}
The two automorphisms $\vartheta=\chi,\chi\Phi$ preserve phases in
the projective multiplication rule for $W(a,b)$.
Consequently $\pi_{a,b}(X)=\vartheta(W(a,b))^* X W(a,b)$ is an
action of the additive group $\Z^2$ for either choice. Set
\begin{align}
 U_{a,b}&=\epsilon^{a+b}M^{-b}S^{-a}A S^a M^b f,\notag\\
 V_{a,b}&=\epsilon^{a+b}(-1)^a\e^{\ii b\theta}
                         M^b S^a B S^a M^b f,\qquad
 Z_{a,b}=(U_{a,b},V_{a,b}),\quad Z_*=Z_{0,0}.
                   \label{eq:Z}
\end{align}
These are precisely $\pi_{a,b}(A)f$ and $\pi_{a,b}(B)f$ with the
respective choices. From \eqref{eq:scattering}, writing $b_t=b_t(y)$,
\begin{align}
 \col{U_{a+1,b}(t-a-1)\\V_{a+1,b}(t+a)}
   &=\frac{\epsilon}{b_{t-r}}
   \begin{pmatrix} b_t&(-1)^{a+1}s_r\e^{-2\ii b\phi_t}\\
         (-1)^{a+1}s_r\e^{2\ii b\phi_t}& b_t \end{pmatrix}
          \col{U_{a,b}(t-a-1)\\V_{a,b}(t+a)}.
                   \label{eq:normalized}
\end{align}
Indeed $\phi_{t-a-1}+\phi_{t+a}+\theta=2\phi_t$. In the inverse
step use $b_{t+r}$ as denominator and change the signs off the diagonal.
We only divide where the denominator is nonzero. Both components
use the same paired coordinates before and after the step.

Consider functions on $-m\le a,b\le m$ as functions on the finite
group of period $m_0=2m+1$ in each variable. Use Fourier coefficients
normalized by the average, with symmetric integer representatives.
For a Hilbert space valued function $Z$ write
\[
          \calW(Z)=\sum_{\ell,h=-m}^m\|\widehat Z(\ell,h)\|.
\]
Use the same notation with only one variable when appropriate.
It suffices to prove the upper bound in \eqref{eq:relative} for
$\limsup_{f\to E}\calW(Z-Z_*)$, omitting the column norm.
In fact insert Fourier inversion in the sums over $a,b$ for $T_j$.
For a single Fourier index the column acts on the vector coefficient
by $\vartheta(\gamma T_j)$, where $\gamma$ multiplies $W(a,b)$ by
$\exp(2\pi\ii(a\ell+bh)/m_0)$. Both automorphisms preserve the
column norm. The triangle inequality proves the reduction.

\section{One direction and the small denominator}\label{sec:axis}
We prove
\begin{equation}\label{eq:one-axis}
 \limsup_{f\to E}\calW(Z_{a,0}-Z_*)
     \le \e^{C\Gamma}
       \left(\sqrt{m/q}+\sqrt{S_{20m}(E)/S_{U_0}(E)}\right)d_E.
\end{equation}
The other direction follows by $\cF$, which fixes $A,B$ and
commutes with both twists. Phases in the transformed Weyl basis
cancel between the two sides of the action. The change of direction
is $(a,b)\mapsto(b,-a)$.

\subsection{A variation estimate for the paired propagation}
Work in one fiber with $b=0$. In \eqref{eq:normalized} and its
inverse subtract the identity, calling the difference $K_a$ for
the step being used. Each entry of the difference is bounded by
\[
                     p_t=\frac{C}{q|b_{t-\sigma r}|},
\]
where $\sigma=1$ for an increasing step in $a$ and $-1$ for a
decreasing step. This also holds in a complex strip of imaginary
width one, since $|b_{t-\sigma r}-\epsilon b_t|\le C/q$.
We use the two directions separately, starting at $a=0$.

In the neighborhood of the rows being estimated assume that among
all accessible edges in any interval of length $40m+20$ there is
at most one exceptional edge with $p_t\le H_0$, $H_0\ge1$.
The sum over the other edges is at most $\rho$, where
$C H_0\rho\le1/2$ for a sufficiently large absolute $C$.
Then the map from initial data $Z_*$ to the increments on the
chosen rows satisfies
\begin{equation}\label{eq:variation}
  \left\|\sum_{\text{steps}}|Z_{\rm next}-Z_{\rm current}|\right\|_2
          \le C H_0\|Z_*\|_{2,\mathrm{accessible}}.
\end{equation}
Absolute values inside the sum are coordinatewise. With no exception
the factor $C H_0$ can be replaced by $C\rho$.

Here is the path count for the estimate. Write each increment as
the last difference matrix times the product of previous matrices
$I+K$. Expand into nonempty ordered lists of difference matrices
ending at the last step. When tracing a path forward from a fixed
input, the first selected step, with coordinate unchanged up to
that step, encounters each possible edge at most once, by the
indices $t-a-1,t+a$ in \eqref{eq:normalized}. This rule repeats
from the new coordinate after a selection. It holds also tracing
backward from a fixed output, allowing the final step to vary.
Two consecutive selections cannot use the same edge. Indeed a
diagonal selection continues in the same direction and an
off-diagonal one reverses the direction, starting at the neighboring
edge in the next step. With no further selection the direction stays
fixed. The physical coordinates move by one site per step and
normalization shifts by at most $m$ positions. Hence the paths in
each count lie within the indicated local interval. With $k$
ordinary selections there are at most $k+1$ gaps for single exceptional
selections. Bounding both row and column sums of the sum of
absolute increment matrices gives
\[
             \sum_{k\ge0}(2\rho)^k(1+2H_0)^{k+1}\le C H_0 .
\]
Without exceptions omit the empty list. Schur's test proves
\eqref{eq:variation}. The same proof applies to selected final rows
by restricting input to the reachable sites. The two orientations
can be analyzed with different exceptional edges.
For the Fourier coefficient at $\ell$ of $Z_{a,0}-Z_*$ this gives
an additional factor $C/(1+|\ell|)$, by writing the difference as
a sum of increments times interval indicators. One may keep just
one orientation and set the other side equal to zero.

\subsection{Real angles outside very small arcs}
Call $t$ a center when $\dn{\phi_t/\pi}\le2d$. On rows farther
than $6m$ from every center there is no exceptional edge. In the
row or column count for these outputs, all edges used are within
$2m+1$ of a retained row, including the normalization shift.
Separation in \eqref{eq:gamma} gives
\[
       \rho\le C/(qd)+C\e^\Gamma m\log(2m)/q
                 \le \e^{C\Gamma}\sqrt{m/q}.
\]
Thus \eqref{eq:variation} gives the first term of \eqref{eq:one-axis}
after summing frequencies, since $\|Z_*\|\to d_E$.

Centers are separated by more than $2U_0$ by \eqref{eq:gamma}.
For the rows within $6m$ of a center $t$, the only possible exceptional
edge is $t$. Put $d_*=c_*\e^{-3\Gamma}/T$ with $c_*$ sufficiently small.
When the distance of $\phi_{t-\sigma r}$ to $\pi\Z$ is at least
$d_*/2$, use $H_0=\e^{C\Gamma}$, since $T/q\le\e^\Gamma$.
The sum for all other edges is at most $C\e^\Gamma m\log(2m)/q$,
small enough by choosing $C_0$ in \eqref{eq:gamma} last.

The initial vectors needed in \eqref{eq:variation} on these rows are
restricted to sites within $10m$ of the centers. On this union
the norm of $f$ is at most
\begin{equation}\label{eq:smallmass}
          C\sqrt{S_{20m}(E)/S_{U_0}(E)}+o_{f\to E}(1).
\end{equation}
Indeed $d R_{U_0}$ is small by separation and the definition of
$U_0$, using $R_{U_0}\le C\e^\Gamma U_0\log(2U_0)$.
Here $c_2$ in \eqref{eq:gamma} is chosen small enough for this use. Apply Lemma~\ref{lem:small}
on short and long windows about each center, reducing its angle
modulo $\pi$ by alternating signs. On each long window take the exact
solution at $E$ with the two central values of $f$. The error is
bounded by a finite constant times the residual on that window.
In fact the recurrence only divides by noncentral edges with a
uniform positive lower bound at the fixed parameters. Squaring,
summing over disjoint long windows, and integrating over the phase
gives \eqref{eq:smallmass}. This argument allows arbitrary approximate
spectral vectors in the direct integral. Replacing $Z_*$ by
$(u_r(E)f,u_{r-1}(E)f)$ costs $o(1)$ in norm, prior to propagation
on these rows. Equation \eqref{eq:variation} gives the second term
of \eqref{eq:one-axis} here.

\subsection{Removal of the singularity using the local equation}
For the remaining rows fix the orientation $\sigma$ and center $t$.
Take $t-\sigma r$ as the origin, and denote its reduced angle in
radians by $z$, with $|z|<d_*/2$. For $|z|\le d_*$ complex, solve the
equation at $E$ on $\win{3T}$ with constant central data
$\xi\in\C^2$. The integer multiple of $\pi$ in the actual angle
can be kept in the coefficients or removed by alternating signs.
The solution $\psi(z)$ is analytic, and
\[
        \|\psi(z)|_{\win{3T}}\|\asymp
                    M_\xi:=|\xi|\sqrt{S_{3T}(E)} .
\]
This follows from \eqref{eq:window}, since $d_*R_{3T}$ is small.
At $\sigma r$ its angle is within $C/q$ of a multiple of $\pi$.
Using \eqref{eq:window} again there, first on the long and then
on the short window, yields
\[
        \|\psi(z)\|_{\text{within }10m\text{ of }\sigma r}
               \le C M_\xi\sqrt{S_{20m}(E)/S_{U_0}(E)} .
\]
All the windows used here lie inside $\win{3T}$.

Propagate from $(u_r(E)\psi(z),u_{r-1}(E)\psi(z))$ and retain
the output rows within $6m$ of $\sigma r$. Each of the resulting
entries for any $|a|\le m$ on the chosen side is analytic through
$z=0$. Indeed on the punctured disk it equals the corresponding
entry calculated directly using $u_r(J(z))S^a$ or $u_{r-1}(J(z))S^a$
and the shifts and signs of \eqref{eq:Z}. The row calculation reaches
only sites within $2r+10m$ of the new origin. The initial polynomial
identities on accessible sites hold by the equation on the window.
Now apply \eqref{eq:scattering} step by step. There is no other
zero denominator in this propagation on the disk. The direct
calculation is analytic, proving removal of the singularity even
if a path visits the exceptional edge more than once.

On the circle $|z|=d_*$ the preceding path estimate applies with
$H_0=\e^{C\Gamma}$. Thus the vector Fourier coefficient of the
difference on the specified rows has norm at most
\[
   \frac{\e^{C\Gamma}}{1+|\ell|}\,d_E M_\xi
                              \sqrt{S_{20m}(E)/S_{U_0}(E)} .
\]
Use the maximum principle for this vector coefficient. For real
$z$ take the actual central values of $f$. The sum of $M_\xi^2$
over all such origins, integrated over phases, is bounded by
$C+o(1)$, since the origins have mutual distances $>6T$ for each
orientation by \eqref{eq:gamma}. The replacement of $f$ by the exact
solution in the \emph{direct} row calculation costs $o(1)$ after
summing squared norms. All its polynomial matrices are bounded at the
fixed parameters, and one uses the residual estimate on the disjoint
windows. No inverse of the exceptional real denominator enters this
replacement. Finally $\log(2m)\le\e^\Gamma$ absorbs the sum over
Fourier indices. This proves \eqref{eq:one-axis}.

\section{Two directions and arbitrary columns}\label{sec:columns}

Let $R$ denote the projection onto sites within $4m$ of any $t$ with
$\dn{\phi_t/\pi}\le d$. It is a spectral projection of $M$.
Write $\widehat R=\cF(R)$. We need two estimates to pass from
one axis to a square.

\begin{lemma}\label{lem:safe}
With the same projection on both coordinates of a pair,
\begin{equation}\label{eq:safe}
   \calW\big((1-R)(Z_{a,b}-Z_{0,b})\big)
        \le \e^{C\Gamma}\sqrt{m/q}\,\calW(Z).
\end{equation}
\end{lemma}
\begin{proof}
For positive $a$ sum the increments in \eqref{eq:normalized} with
step index $u=0,\ldots,a-1$, each equal to the difference matrix
times $Z_{u,b}$. For negative $a$ use the inverse differences and
$Z_{u+1,b}$ for $a\le u<0$. Set any pair of rows with
$\dn{\phi_t/\pi}\le d$ to zero in the difference matrices.
This does not affect the retained entries since the pairing indices
are within $m+1$ of $t$. The remaining entries are bounded by
$C/(q\dn{\phi_t/\pi})$. Here we estimate one increment at a time
and keep the full $Z$ on the right.

Insert one Fourier mode of $Z$ with vector coefficient $g$. At a
target frequency $(\ell,h)$, summation in $a$ for each $u$ is over
an interval, with normalized modulus $\le C/(1+|\ell|)$. Write $v$
for $h$ minus the source second frequency, modulo $m_0$.
Summation in $b$ on the diagonal requires $v=0$. Off the diagonal
it costs at most
\[
             C/(1+|v\pm m_0\phi_t/\pi|_{m_0}),\qquad
             |x|_{m_0}=\dist(x,m_0\Z).
\]
For each output row, or each input column, $t$ runs with step
$\pm1$ as $u$ varies. Place $\phi_t/\pi$ in the nearest bin with
center $j/m_0$ modulo one. Each bin occurs at most $C\e^\Gamma$
times by \eqref{eq:gamma}. Hence both absolute row and column
sums for the off-diagonal contributions are at most
\[
 \frac{C\e^\Gamma}{q(1+|\ell|)}
 \left(\frac{d^{-1}}{1+|v|_{m_0}}+
  m\sum_{j=-m}^m\frac1{(1+|j|)(1+|v\pm j|_{m_0})}\right).
\]
For the diagonal replace the parentheses by
$\one_{v=0}(d^{-1}+m\log(2m))$. Apply Schur's test and sum over
$\ell,h$. The bound on the sum of norms is
$C\e^\Gamma\log^3(2m)(d^{-1}+m)\|g\|/q$, as required after
increasing $C$ in the exponent. These bounds hold in each phase and
therefore in the direct integral. Sum over source modes.
\end{proof}

\begin{lemma}\label{lem:uncertainty}
One has $\|R\widehat R\|^2\le \e^{C\Gamma}m d$.
\end{lemma}
\begin{proof}
The sites of $R$ form clusters of length $8m+1$ whose centers
are separated by $\ge c\e^{-\Gamma}/d$, by \eqref{eq:gamma}.
In a fiber $\widehat R$ is the spectral projection of $S$ on
a union of $O(m)$ arcs of widths $O(d)$ in the ordinary Fourier
circle. Their centers $\beta$ are separated by $c\e^{-\Gamma}/m$.
Indeed the zeros of $\sin\phi$ give two points per translate of
the rotation, and doubling the angle gives the separation between
different translates.

Let $H_1=\lfloor c_1\e^{-\Gamma}/d\rfloor$ with a small absolute
$c_1>0$. Then $H_1\gg m$. Majorize the arc indicator by
\[
     p(x)=C\sum_\beta\left|H_1^{-1}
               \sum_{j=0}^{H_1-1}\e^{2\pi\ii j(x-\beta)}\right|^2.
\]
Its degree is $<H_1$, so $R p(S)R$ has no cross terms between
clusters. For a vector from one cluster its Fourier transform $F$,
after removing a phase, is of degree at most $8m$.
As in the sampling argument of Lemma~\ref{lem:gain}, uniformly in $v$,
\[
      \sum_\beta |F(\beta+v)|^2\le C\e^\Gamma m\|F\|_2^2 .
\]
Integrate against one translated-to-zero kernel of mean $1/H_1$.
This bounds the compression by $C\e^\Gamma m/H_1$ on each cluster.
Use positivity and $\|R\widehat R\|^2=\|R\widehat R R\|$ to conclude.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:relative}]
Rotate \eqref{eq:safe} by $\cF$ to get the bound for
$(1-\widehat R)(Z_{a,b}-Z_{a,0})$. The spatial unitary representing
$\cF$ here acts in the tracial direct integral, so the bound applies
to arbitrary $f$. By Lemma~\ref{lem:uncertainty} and the choice of
$C_0$ in \eqref{eq:gamma}, $\|R\widehat R\|\le1/2$. Thus
\[
       \|v\|\le C(\|(1-R)v\|+\|(1-\widehat R)v\|).
\]
Apply this to every Fourier coefficient of $Z-Z_*$. The two estimates
give
\begin{align*}
 \calW(Z-Z_*)&\le C\calW(Z_{a,0}-Z_*)+C\calW(Z_{0,b}-Z_*)\\
 &\qquad+\e^{C\Gamma}\sqrt{m/q}\,(\calW(Z-Z_*)+\|Z_*\|).
\end{align*}
Absorb the last small coefficient, use \eqref{eq:one-axis} and its
rotation, and apply the Fourier reduction after \eqref{eq:Z}.
\end{proof}

\section{Local pressure from one-sided conditional estimates}
\label{sec:local}
We return to \eqref{eq:digits} and $L=\log(2N)$. The estimates
below are uniform with this same bound for any terminal index $h\le N$.
Let $b_0=\lceil L^5\rceil$ and take $0\le n<k=n+b_0<h$.
Write
\begin{equation}\label{eq:gap}
 V_0=W_k/W_h,\quad A_*=\sum_{n<j\le k}a_j,\qquad
                     \mathcal E=C_{s_*}(L^6+A_* L).
\end{equation}
The constant in $\mathcal E$ may increase. The symbol $\e^{\pm B}$
in an equality denotes upper and lower bounds with the two factors
$\e^B,\e^{-B}$.

\begin{prop}\label{prop:localized}
For $0\le s\le s_*$ and every $E_0\in K$, let
$I=B(E_0,c_0/(l_{q_n}W_n(E_0)))$, with fixed sufficiently small $c_0$.
Then
\begin{align}
  \int_I V_0^s\dd\nu
       &=\e^{\pm C_{s_*}L^6}\av{V_0^s}/q_n,\label{eq:Vball}\\
  Z_h&=\e^{\pm\mathcal E}(q_h/q_n)Z_n\av{V_0^s},\label{eq:ZV}\\
  q_h\int_I W_h^{-s}\dd\nu
       &=\e^{\pm\mathcal E}W_n(E_0)^{-s} Z_h/Z_n.\label{eq:loc}
\end{align}
All $Z$'s here are at the original frequency and the same $s$.
\end{prop}

\subsection{Choice of the blocks}
Starting at $i=k$, partition $(k,h]$ successively into intervals
$(i,j]$ of lengths
\begin{equation}\label{eq:blocks}
            j-i=\min(h-i,\lfloor(i-n)/L^4\rfloor).
\end{equation}
There are $O(L^5)$ intervals, by geometric growth of $i-n$
before the last. For each interval take the cuts in \eqref{eq:cuts},
with $q=q_i$ and $T=q_j$. We will also use the same intervals
at frequencies obtained by deleting all or part of the first $n$
digits and possibly modifying the first digit. This is allowed
provided the digits in positions $n+1,\ldots,h$ remain as a common
final word, with at least 20 controlled digits beyond $h$.
When deleting a prefix, use corresponding denominator indices in the
shorter word.

In Proposition~\ref{prop:relative} we may take
\[
       \Gamma=C_3(1+j-i)L,\qquad
       m=\lceil q_n N^{C_4}\rceil
\]
at the original frequency. At the intermediate frequencies we may take
$m=\lceil N^{C_4}\rceil$. Here $C_3$ is large depending on $D$,
and $C_4$ is any fixed constant. Indeed the arithmetic assumptions
in \eqref{eq:gamma} follow from \eqref{eq:sep} and the bound on
the digits. Write $u=i-n\ge b_0$. We have
$\Gamma\le C u/L^3$, $q/m\ge\e^{c u}$ and $U_0/m\ge\e^{c' u}$.
The last two assertions use Fibonacci growth. There are at least
$c'' u/L$ consecutive denominator intervals inside $[20m,U_0]$
by the digit bound. Thus \eqref{eq:gain} gives the following error
factor in \eqref{eq:relative},
\begin{equation}\label{eq:epsilon}
     \e^{C\Gamma}\left(\sqrt{m/q}+
      \sqrt{S_{20m}(E)/S_{U_0}(E)}\right)
                    \le\e^{-c(i-n)/L^2}
\end{equation}
for all the cuts and all $E\in K$ of the respective frequency.
In particular this tends to zero faster than any inverse power of $N$.

\subsection{A joint law and its conditional masses}
Choose $M_0=\lceil q_n N^{C_5}\rceil$, with $C_5$ fixed sufficiently
large below and $C_4>C_5+2$. For integers $|a|,|b|<M_0$ set
\[
 \pi_{ab}=M_0^{-2}(1-|a|/M_0)(1-|b|/M_0),\qquad
 \cA(Y)=\sum_{a,b}\pi_{ab} W(a,b)^*Y W(a,b).
\]
Let $\Pi$ be the probability on $K\times K$ given by
\[
       \int f(E)g(F)\dd\Pi=\tau(f(H)\cA(g(H))).
\]
For a single unitary the measure is the joint spectral measure
of right and left multiplication by $H$ at that unitary in trace
$L^2$. Thus the formula defines a positive measure. Both marginals
are $\nu$, and symmetry follows by replacing $(a,b)$ by $(-a,-b)$.
The multiplier of $\cA$ on $W(v,w)$ is $p(v)p(w)$ with
\[
    p(v)=M_0^{-2}\left|\sum_{a=0}^{M_0-1}\e^{\ii\theta av}\right|^2
             \le C(1+M_0\dn{v\alpha/2})^{-2}.
\]
For the tests $Y^\pm(H)$ of Lemma~\ref{lem:tests}, and the identity,
we have
\begin{equation}\label{eq:avg}
  \tfrac12\tau(Y)I_{\rm op}\le \cA(Y)\le 2\tau(Y)I_{\rm op}.
\end{equation}
Indeed each coefficient of $Y\ge0$ is bounded by $\tau(Y)$.
For $|v|\le q_n N^{C_6}$, containing the support of either test,
the points $v\alpha/2$ are separated on the circle by at least
$c/(q_n N^{C_6+D})$ by best approximation. The separation only
uses $O(\log N)$ levels after $n$, which are available. The
nonzero multipliers in this one-dimensional range have sum
$O(N^{2(C_6+D-C_5)})$. Use both directions, taking $C_5>C_6+D+2$.
Conditional expectation of the two tests in \eqref{eq:avg} now gives
\begin{equation}\label{eq:ball-prob}
             \Pi(F\in I\mid E)\asN1/q_n
                              \qquad(\nu\text{-a.e. }E).
\end{equation}
Here the exceptional set may depend on the fixed center $E_0$.

\subsection{A positive weight in the column}
Let $Y^+=g^2$ with $g$ a real polynomial and take the column
\[
             T_{ab}=\sqrt{\pi_{ab}}\,g(H)W(a,b).
\]
Its squared column norm is $\|\cA(Y^+(H))\|\lesN1/q_n$,
and its half-width is at most $m$. For every positive cut $r$
in a block, apply \eqref{eq:relative} and \eqref{eq:epsilon}.
For the free terms use
$\colnorm{(\vartheta(T_{ab}))}=\colnorm{(T_{ab})}$ for either twist,
and $\|Af\|^2+\|Bf\|^2\to D_r(E)$. We obtain
\[
  \limsup_{f\to E}\sum_{a,b}
         \left(\|A T_{ab} f\|^2+\|B T_{ab} f\|^2\right)
                    \lesN D_r(E)/q_n .
\]
For a positive operator $Y$, a bound on its compression to
$\one_{(E-\delta,E+\delta)}(H)$ bounds the trace on that projection
divided by its trace. Apply this to the sum of squares above and
let $\delta\downarrow0$. Differentiation of finite Borel measures on
the line gives the bound for the conditional mean. In particular,
using $Y^+\ge\one_I$ and summing over the cuts, we have
\begin{align}
   \E_\Pi[\one_I(F)D_{i,j}(F)\mid E]&\lesN D_{i,j}(E)/q_n,
                                  \label{eq:weighted}\\
   \E_\Pi[D_{i,j}(F)\mid E]&\le C D_{i,j}(E).\label{eq:plain}
\end{align}
For the second estimate take $g=1$. The constant summand uses
\eqref{eq:ball-prob} in the first estimate. Importantly, the number
of cuts does not multiply the right side.

\begin{proof}[Proof of Proposition~\ref{prop:localized}]
Condition on $E$ and $F\in I$. By \eqref{eq:ball-prob},
\eqref{eq:weighted} and Markov's inequality, with probability at least
$1/2$ we have $D_{i,j}(F)\le N^{C_7}D_{i,j}(E)$ for every block.
Choose $C_7$ large enough to sum the failure probabilities.
By \eqref{eq:cuts}, on this event
$V_0(F)\ge\e^{-C L^6}V_0(E)$. Integrating gives the lower bound
in \eqref{eq:Vball}. For the upper bound condition on $F$ instead.
By symmetry and \eqref{eq:plain}, with probability at least $1/2$
one has $V_0(E)\ge\e^{-C L^6}V_0(F)$. Integrating this time gives
\[
 \tfrac12\e^{-C_{s_*} L^6}\int_I V_0^s\dd\nu
     \le \int\one_I(F)V_0(E)^s\dd\Pi
     \lesN q_n^{-1}\av{V_0^s}.
\]
No intersection of the two events is used.

By \eqref{eq:step} and \eqref{eq:CDbounds}, on $I$ we have
$W_k=\e^{\pm C(1+A_* L)}W_n(E_0)$. Substitute in
\eqref{eq:Vball}, multiply by $W_n(E_0)^{-s}$ and integrate in
$E_0$. For each fixed $F\in K$ the centers with $F\in I$ have mass
$\asN1/q_n$. Indeed those centers are between the corresponding
balls about $F$ with radii divided and multiplied by four, by
\eqref{eq:CDbounds}, and Lemma~\ref{lem:tests} applies.
Interchanging integrals gives \eqref{eq:ZV}.
Substitution back into the fixed-center estimate gives \eqref{eq:loc}.
\end{proof}

\section{A change of frequency with exact marginals}\label{sec:module}
We need the law of $V_0$ after deleting the first $n$ digits.
The two elementary maps used to insert a digit $a$ are
\[
   \mathscr L(x)=x/(1+x),\qquad \mathscr S(x)=1-x,\qquad
   1/(a+x)=\mathscr L^{a-1}\mathscr S\mathscr L(x).
\]
For $\mathscr S$ use the same energy. The densities agree by the
physical representation, and the squared $u_r$ agree because the
squared bonds do. For $\mathscr L$ use the notation
\[
      \lambda=1+\alpha,\qquad \alpha'=\alpha/\lambda,\qquad
      s(x)=2\sin(\pi x),\quad g(A)=(-1)^{A(A-1)/2}\quad(A\in\Z).
\]
Here $\alpha$ can be any current source frequency. A prime denotes
the target. Arguments of $s$ in the next sections are in half-turns.

\subsection{The real-line pair}
For smooth functions $f$ of compact support define
\[
          V_f e_j=\sum_{N\in\Z} g(N) f(j\alpha-N)e_{j+N}.
\]
The integer label $N$ in this formula is local and does not indicate
the length of a digit segment. The number of terms in any row or
column is bounded in terms of the support size. Set
\begin{align*}
 (\mathcal A f)(y)&=s(y)f(y-\lambda)+s(y+\lambda)f(y+\lambda),\\
 (\mathcal B f)(y)&=-s((y-1)/\lambda)f(y-1)-s(y/\lambda)f(y+1),\\
 (\mathcal P f)(y)&=f(-\alpha-y).
\end{align*}
These bounded self-adjoint operators on $L^2(\R)$ commute. To verify
the first commutation, the identities
\begin{equation}\label{eq:module}
             V_f J=V_{\mathcal A f},\qquad J' V_f=V_{\mathcal B f}
\end{equation}
follow by substituting $y=j\alpha-N$ and
$(j+N)\alpha'=N+y/\lambda$. For the first identity the contributing
labels are $N+1,N-1$, giving $s(y),-s(y+\alpha)=s(y+\lambda)$.
Injectivity on continuous functions follows by density of
$\{j\alpha-N\}$. The reflection commutes by the sine identities.

Write $\Tr_v$ for the trace of the compression to $[0,v)$ on the
integer lattice. For compactly supported continuous $f,h$,
equidistribution gives
\begin{equation}\label{eq:traces}
  \lim_{v\to\infty}v^{-1}\Tr_v V_f^*V_h=\int\bar f h,\qquad
  \lim_{v\to\infty}v^{-1}\Tr_v V_h V_f^*=\lambda^{-1}\int\bar f h .
\end{equation}
Indeed the two functions averaged are the periodizations of
$\bar f h$ with periods $1,\lambda$, using $y=\lambda(t\alpha'-N)$
for the target row $t$. Let $\Omega_f$ be the joint spectral measure
of $\mathcal A,\mathcal B$ at $f$. For a finite sum
$F(E,F')=\sum_i p_i(E)q_i(F')$ define
$R_f=\sum_i q_i(J')V_f p_i(J)$. Then
\begin{equation}\label{eq:quadratic}
  \int |F|^2\dd\Omega_f
     =\lim_{v\to\infty}v^{-1}\Tr_v R_f^* R_f
     =\lambda\lim_{v\to\infty}v^{-1}\Tr_v R_f R_f^* .
\end{equation}
For polynomials this is \eqref{eq:module}--\eqref{eq:traces}.
It extends to continuous $p_i,q_i$ on $[-4,4]$ by uniform approximation.

\subsection{A probability with prescribed densities of states}
Set
\[
 w(y)=\lambda^{-1}\big(\one_{[-1/2,1/2]}*
            \one_{[-\lambda/2,\lambda/2]}\big)(y+\alpha/2).
\]
This density has integral one, support $[-\lambda,1]$ and periodized
sums $1$ and $1/\lambda$ at periods $1$ and $\lambda$, respectively.
Write $w=\sum f_i^2$ with real functions each supported on an interval
of length less than one. Then
\begin{equation}\label{eq:Omega}
                     \Omega=\sum_i\Omega_{f_i}
\end{equation}
is a probability with marginals $\nu_\alpha,\nu_{\alpha'}$.
In fact a polynomial in either operator contributes only its
zero-shift coefficient to the corresponding single-variable integral.
For $\mathcal A$ this coefficient is 1-periodic and for $\mathcal B$
it is $\lambda$-periodic, since only even length closed paths occur.
Along a fiber the respective bond angles in half-turns have
increments $\lambda$ and $1/\lambda=1-\alpha'$. Removing signs
by diagonal conjugation and, for the second family, reversing the
sign of the phase gives the two sine models. The respective uniform
averages of the zero-shift coefficients are therefore the moments of
the two claimed measures.

In this paragraph $N$ again denotes the large digit bound parameter.
Put $\delta=N^{-D-6}$. Choose the decomposition in \eqref{eq:Omega}
so that there are a bounded number of smooth terms supported at
distance at least $\delta$ from the two endpoints, with
\begin{equation}\label{eq:gevrey}
     \|f_i^{(k)}\|_\infty\le(C/\delta)^{C(k+1)}(k!)^2 .
\end{equation}
The remaining terms together have each marginal dominated by $C\delta$
times the corresponding density of states. To see this, convolve
$\sqrt w$ with a positive normalized Gevrey kernel of order two and
width $\delta^2$, and subtract $C_1\delta$. By uniform
$1/2$-H\"older continuity this gives a function bounded above by
$\sqrt w$, positive at distance at least $\delta$ inside the endpoints
for $N$ large. Cut off over distances $\delta$ to $2\delta$ and
split by a fixed smooth partition with sum of squares one and
supports shorter than one. The deficit in squared density is
nonnegative and at most $C\delta$, since $w=O(\delta)$ at the edges.
Split its square root measurably on short intervals and apply the
marginal argument to both periodized sums of the deficit.
For the Gevrey cutoffs use $\exp(-1/t)$ on $t>0$ extended by zero,
whose derivative estimates follow by Cauchy's formula on a disk of
radius $c t$ and optimization. Products and normalization by functions
bounded away from zero preserve such bounds by the Leibniz rule.
We may split each smooth term into its even and odd parts under
$\mathcal P$, without altering the sum of joint measures since the
reflection commutes with the pair. Their supports can now consist
of two intervals. Write $\sigma=\pm1$ for this parity.

\section{Changing the polynomial kernel}\label{sec:charts}

In this section $N$ in integer labels is unrelated to the digit bound.
For a positive cut $r$ at denominator $q$ write
\begin{equation}\label{eq:labels}
      r\alpha=P+\delta,\qquad |\delta|\le3/q,\qquad
      r'=r+P,\qquad r'\alpha'-P=\delta/\lambda .
\end{equation}
Here $\delta$ denotes the signed return error. We write $\rho$ for
the distance of a smooth support to the endpoints, which will later
be at least $N^{-D-6}$ in the notation of Section~\ref{sec:module}.
Use $|\delta|\ll\rho$.
\subsection{The double sine}
Use the following normalization of the classical double sine
(see also \cite{Kopp} for modular transformations of related products).
For $0<\Re z<1+\lambda$ define
\[
 \log C_\lambda(z)=\int_0^\infty
 \left(\frac{\sinh((1+\lambda-2z)t)}{2\sinh t\,\sinh(\lambda t)}
        -\frac{1+\lambda-2z}{2\lambda t}\right)\frac{\dd t}{t},
 \qquad D(x)=C_\lambda(1-x).
\]
The use of $D$ for this meromorphic function is confined to this section.
The integral is locally uniformly convergent, by cancellation at zero
and exponential decay of the hyperbolic ratio at infinity.
Thus $C_\lambda$ has no zeros in the strip and is positive on its
real interval. Reflection gives $C_\lambda(z)C_\lambda(1+\lambda-z)=1$.
Moreover,
\[
 C_\lambda(z+1)=s(z/\lambda)C_\lambda(z),\qquad
 C_\lambda(z+\lambda)=s(z)C_\lambda(z).
\]
For the first equation subtract the two integrals and change variable.
With $u=z/\lambda$ the difference is
\[
 \int_0^\infty\left(\frac1t-
       \frac{\cosh((1-2u)t)}{\sinh t}\right)\frac{\dd t}t .
\]
For $0<u<1$ the derivative is
$2\int_0^\infty\sinh((1-2u)t)/\sinh t\,\dd t=\pi\cot(\pi u)$
by the geometric series and the partial fractions of the cotangent.
The mean in $u$ is zero. To interchange integration use the uniform
Taylor remainder for $t\le1$ and integrate the two positive terms
separately for $t>1$. This proves the formula since $\log s(u)$ also
has zero mean on $(0,1)$. The other equation follows by the same
subtraction. These identities extend $C_\lambda$ meromorphically.

In particular $D$ is regular and nonzero for $-\lambda<\Re x<1$,
and
\begin{align}
 \frac{D(x-1)}{D(x)}&=s((x+\alpha)/\lambda),&
 \frac{D(x+\alpha)}{D(x)}&=\frac{s((x+\alpha)/\lambda)}{s(x+\alpha)},
       \label{eq:Dmove}\\
 D(x)D(-\alpha-x)&=1,&
 D(x)D(-x)&=\frac{s(x/\lambda)}{s(x)},\qquad D(0)^2=1/\lambda .
       \label{eq:Dref}
\end{align}
On $\Re x<1$ the function $D$ has no poles and vanishes at
$-\lambda-a\lambda-b$ for $a,b\in\Z_{\ge0}$. On $\Re x>-\lambda$
the reciprocal has no poles and vanishes at $1+a\lambda+b$.
These assertions follow by iterating the shifts into the strip.

For $k\ge0$ let $G_k^\alpha(x)=\prod_{j=1}^k s(x+j\alpha)$,
so $G_k^\alpha(0)=d_k$. For any integer $L$ such that $k+L\ge0$,
\begin{equation}\label{eq:Dprod}
 G_{k+L}^{\alpha'}(x/\lambda)
     =g(L)G_k^\alpha(x)\frac{D(x+k\alpha-L)}{D(x)} .
\end{equation}
Indeed start with $k=L=0$. Increasing $k$ by one on both sides adds
the factor $(-1)^L s((x+k\alpha-L+\alpha)/\lambda)$.
An increment of $L$ adds the same factor, by \eqref{eq:Dmove}
and $g(L+1)/g(L)=(-1)^L$. The identities are reversible as meromorphic
identities, covering negative $L$ as well.

\subsection{Matrix elements and integer labels}
For $l=0,1$ put
\[
 n=r-l,\quad n'=r+P-l,\quad d=n\alpha-P=\delta-l\alpha.
\]
The index $l$ in this section distinguishes the two polynomials.
Fourier harmonics below will be indexed by $h$.
Let $j,N$ be arbitrary integers and $j'=j+N$, $y=j\alpha-N$.
If $0\le k\le n$, $k'=k+L$ and $0\le k'\le n'$, set
\begin{align*}
 i&=j+n-2k, & M&=N+P-2L, & i'&=i+M=j'+n'-2k',\\
 v&=i\alpha-M,&
 \xi&=\frac{y-v+d}{2}=k\alpha-L=\lambda k-k',&
 Z&=\frac{y+v-d}{2}=y-\xi .
\end{align*}
For the matrix elements $A_{ij}^{(n)}=(u_n(J))_{ij}$ and
$A_{i'j'}^{\prime(n')}=(u'_{n'}(J'))_{i'j'}$ one has
\begin{align}
 A_{i'j'}^{\prime(n')}&=g(P)g(M)g(N)
          \mathcal D(y,v;d) A_{ij}^{(n)},\label{eq:Dkernel}\\
 \mathcal D(y,v;d)&=
 \frac{D(Z+d)}{D(Z)}\frac{D(0)^2}{D(\xi)D(d-\xi)} .
 \label{eq:Dweight}
\end{align}
Use \eqref{eq:poly} and \eqref{eq:Dprod} on the numerator product
with argument $Z$, and on the two denominator products at zero.
The integer parts of the source and target numerator arguments are
both $N-L$ since $(j-k)\alpha=Z+N-L$ and
$(j'-k')\alpha'=Z/\lambda+N-L$. The sign is
\[
 (-1)^{P(N-L)}g(P)g(L)g(P-L)=(-1)^{PN+L}=g(P)g(M)g(N).
\]
All these equalities between matrix elements apply in the direction
where the relevant multiplier is regular. Zeros in the numerator
product are accounted for by evaluating its meromorphic identity at
a regular point of the ratio, or the inverse ratio for the reverse
identity. For legal $k,k'$ neither $D(\xi)$ nor $D(d-\xi)$ can have
a zero or pole, by irrationality of $\lambda$ and nonnegativity of
the corresponding source and target indices.

The two limiting multipliers take a simple form. From
\eqref{eq:Dmove}--\eqref{eq:Dref}, as meromorphic identities,
\begin{equation}\label{eq:Dlimit}
 \mathcal D(y,v;0)=\Psi((y-v)/2),\quad
 \mathcal D(y,v;-\alpha)=\Psi((y+v+\alpha)/2),\quad
 \Psi(t)=\frac{\sin(\pi t)}{\lambda\sin(\pi t/\lambda)},
 \quad\Psi(0)=1 .
\end{equation}
In particular $\Psi$ vanishes at every nonzero integer and
$1/\Psi$ vanishes at every nonzero integer multiple of $\lambda$.

\subsection{Two exact reindexings}
Let $f$ be a real smooth function from Section~\ref{sec:module},
with the indicated support margin $\rho$. For $u'_{n'}(J')V_f$
the forward multiplier is regular in the region

\begin{equation}\label{eq:chartplus}
 \xi>-\lambda,\qquad d-\xi>-\lambda,\qquad
 Z+d<1,\qquad Z>-\lambda .
\end{equation}
For fixed $y,d$ the allowed $v$ form an interval of length strictly greater than $2\lambda$.
In fact the center of a closed interval of length $2\lambda$ inside it
may be chosen between
\[
 \max(y-\lambda-d,-\lambda+d-y)
 \quad\text{and}\quad
 \min(y+\lambda+d,2-\lambda-d-y).
\]
The four pairwise differences between upper and lower candidates are
$2(\lambda+d),2(1-y),2(\lambda+y),2(1-d)$ in some order.
They are bounded below by $c\rho$ since
$-\lambda+\rho\le y\le1-\rho$ and $|\delta|$ is small.

Split $f$ into a sum of $O(1/\rho)$ compactly supported Gevrey
pieces $f_*$ so that on each piece the same slightly longer interval
of $v$ works for all $d$ in a $c\rho$ neighborhood of $-l\alpha$.
Take $\varphi(v)$ supported inside this interval, of the same Gevrey
order, such that $\sum_{k\in\Z}\varphi(v+2k\lambda)=1$.
For example normalize a cutoff equal to one on a central interval of
length $2\lambda$ by its periodized sum. Use a separate such cutoff for
each piece. All multiplier evaluations below are inside compact subsets
of \eqref{eq:chartplus}, with zero extension outside the supports.

Fix an output site $t'$ of the target. For a single piece its contribution
to $(u'_{n'}(J')V_f F)_{t'}$ is exactly
\begin{equation}\label{eq:forward-reorder}
 g(P)\sum_{i+M=t'} g(M)\varphi(v)
       \sum_j A^{(n)}_{ij}\,\mathcal F_{M,v}(j\alpha)F_j,
 \qquad v=i\alpha-M ,
\end{equation}
where the input multiplier is the two-periodic function
\[
 \mathcal F_{M,v}(x)=
 \sum_{N\equiv M-P\ (2)} f_*(x-N)\mathcal D(x-N,v;d).
\]
To justify the reordering, start with a target coefficient from $j+N$
with index $0\le k'\le n'$. For $M\equiv N+P\pmod 2$ set $i=t'-M$,
$L=(N+P-M)/2$, $k=k'-L$. As $M$ varies the values of $v$ are spaced by
$2\lambda$. Their $\varphi$ weights sum to one.
On the support, $\xi=\lambda k-k'>-\lambda$ implies $k\ge0$.
The condition on $d-\xi$ gives $n-k\ge0$ as well. Conversely a legal
source index $k$ could give $k'<0$. Then $\xi\in1+\lambda\Z_{\ge0}+
\Z_{\ge0}$, so the factor $1/D(\xi)$ vanishes. The other end $k'>n'$
is handled by $d-\xi$. These are precisely the extra terms, and the
sign left by \eqref{eq:Dkernel} after multiplication by $g(N)$ is
$g(P)g(M)$. This proves \eqref{eq:forward-reorder}, including zero entries.

Use $u_n(J)V_f^*$, now at a fixed output $i$. There is an exact
reordering, for each piece, of the form
\begin{equation}\label{eq:reverse-reorder}
 g(P)\sum_M g(M)\varphi(v)
       \sum_{j'} A^{\prime(n')}_{i+M,j'}\,
                  \mathcal F^{\leftarrow}_{M,v}(j'\alpha')F'_{j'},
 \qquad v=i\alpha-M ,
\end{equation}
where
\[
 \mathcal F^{\leftarrow}_{M,v}(x)
 =\sum_{N\equiv M-P\ (2)}
       f_*(\lambda(x-N))\,\mathcal D(\lambda(x-N),v;d)^{-1}.
\]
Indeed $j=j'-N$ gives $y=j\alpha-N=\lambda(j'\alpha'-N)$.
The spacing of $v$ for each parity is now $2$. For the reciprocal
multiplier use the inequalities
\begin{equation}\label{eq:chartminus}
 \xi<1,\qquad d-\xi<1,\qquad Z+d>-\lambda,\qquad Z<1 .
\end{equation}
The center of an interval of length $2$ can be taken strictly between
$\max(y+d-1,1-2\lambda-d-y)$ and $\min(y+1-d,1+d-y)$,
with the same four margins as before. Take the pieces and period-$2$
partition weights accordingly. Starting with a legal source $k$ gives
$k'=\lambda k-\xi>-1$ and $n'-k'>-1$. For a legal target $k'$ giving
$k<0$, one has $\xi\in-\lambda-\lambda\Z_{\ge0}-\Z_{\ge0}$, so
$D(\xi)=0$ in the reciprocal multiplier. Similarly if $k>n$.
This proves \eqref{eq:reverse-reorder} with the same sign computation.

\subsection{Evaluation of the free terms}
The cutoffs can be chosen with margin $c\rho$ in the strict
inequalities and with \eqref{eq:gevrey} for $\delta$ replaced by
$\rho$. For either reordering the Fourier coefficients in $x$
are therefore bounded by
\begin{equation}\label{eq:gevcoeff}
     C\rho^{-C}\exp(-c\rho^C\sqrt{|h|}),\qquad h\in\Z .
\end{equation}
Indeed the analytic factors and their first $d$ derivatives are bounded
by $C\rho^{-C}$ in complex neighborhoods of size $c\rho$.
To see this for $D$ on $\Re x<1$ and for $1/D$ on $\Re x>-\lambda$,
use the integral on compact subsets of the basic strip and the shift
formulas. Toward the extended side only multiplication by sines
is needed. Near the opposite boundary a single division by a sine
at distance $\ge c\rho$ from its zero suffices. The arguments are
confined to bounded sets and $\lambda\in[1,2]$. Cauchy's estimate
and \eqref{eq:gevrey} now give \eqref{eq:gevcoeff} by integrating by
parts $k$ times and optimizing $k$. For a fixed harmonic the outer
relabelings have bounded row and column multiplicity since $v$ lies
in a fixed bounded interval. Thus the bound for one coefficient,
up to an absolute factor, also controls the operator multiplying the
output of the corresponding harmonic.

In the forward calculation replace the action of $A$ on an input
modulation $M^h$ by $\chi(M^h)A$, and that of $B$ by $\chi\Phi(M^h)B$.
Here $M$ in $M^h$ denotes the modulation operator of Section~\ref{sec:model}.
The Fourier series then evaluates its input multiplier at
\[
       i\alpha+P\quad(l=0),\qquad
       -i\alpha-\alpha+P\quad(l=1)
\]
and applies it to the corresponding polynomial output at $i$.
Thus the input arguments $y$ are $v$ or $-v-\alpha$ modulo 2,
respectively. At $d=-l\alpha$ all noncentral translates in this
sum vanish by \eqref{eq:Dlimit}. At the central translate,
$\varphi(v)=1$ if the piece is nonzero. Indeed $v\pm2\lambda$
violate one of the first two strict inequalities in
\eqref{eq:chartplus} for $l=0$, and one of the last two for $l=1$.
Hence summing the pieces gives $f(v)$ or $f(-v-\alpha)=\sigma f(v)$.
Restoring $d$ costs at most $C\rho^{-C}|\delta|$ in operator norm
on the polynomial output. The free term at zero signed error is
$g(P)\sigma^l V_f u_n(J)$.

For \eqref{eq:reverse-reorder} use the target twists on the target
modulations. The two arguments of $f_*$ are $v$ or $-v-\alpha$
modulo $2\lambda$, since $\lambda((i+M)\alpha'-M)=v$ and
$\lambda\alpha'=\alpha$. Use the zeros of $1/\Psi$ now.
At the central translate $v\pm2$ violate the corresponding pair
of strict inequalities in \eqref{eq:chartminus}. This gives
$g(P)\sigma^l V_f^* u'_{n'}(J')$ with the same bound on the cost
of restoring $d$.

\section{Composing comparisons without losing conditional mass}
\label{sec:match}

Return to the integer length parameter $N$, with terminal index $N$
in \eqref{eq:gap}. Take $n,l\ge N/3$, $n+l=N$ and
$\gamma=G^n\alpha$. A tilde denotes the model at $\gamma$.
Use the common blocks \eqref{eq:blocks} in the last $l$ digits.
We claim
\begin{equation}\label{eq:compare}
      \av{(W_k/W_N)^s}_\alpha
          =\e^{\pm C_{s_*}L^6}\av{(\widetilde W_{b_0}/
                     \widetilde W_l)^s}_\gamma,\qquad 0\le s\le s_* .
\end{equation}

\subsection{Integer cuts through the insertions}
Start with threshold $2/q$ at each block in the tail model and
carry along the pairs $(P,r)$ of nearest integer and position.
For an insertion of one digit use the maps at the beginning of
Section~\ref{sec:module}. In the step $\mathscr L$, replace $(P,r)$
by $(P,r+P)$ and a denominator $q$ with numerator $p$ by $q'=q+p$.
Then
\[
   (r+P)\alpha'-P=(r\alpha-P)/\lambda,\qquad q'/q=\lambda+O(q^{-2}).
\]
For $\mathscr S$ replace $(P,r)$ by $(r-P,r)$ and leave $q$
unchanged. These rules also hold for convergents at the corresponding
levels, since $\mathscr L$ increases the first digit by one and
$\mathscr S$ after that step inserts a leading 1 and subtracts one
from the next digit. In particular the finite word of all the last
$l$ digits is restored on insertion of a full digit. The intermediate
step increasing its first digit by one is harmless. A block starts
at least $b_0$ levels into this word. Its initial denominator is at
least $\exp(c b_0)$ at every intermediate step, and its final
denominator $T$ is transformed by the same rule. All digits up to
the required end and 20 beyond it are bounded by $2N^D$ if the
original list is bounded by $N^D$.

For $\mathscr L$ the inverse rule on near returns is
$r=r'-P$. It is nonnegative and order preserving there, with
strict order on near returns. Indeed $\alpha'<1/2$, and a coincidence
for consecutive positions would require two near returns a step
apart with labels differing by one, which is impossible. The forward
rule is strictly increasing. Both endpoints correspond, so that no
position in the indicated interval is missed. The transformed threshold
constant is multiplied by $q'/(\lambda q)=1+O(q^{-2})$.
There are at most $C N^{D+1}$ elementary steps, and thus all
thresholds stay in the range of \eqref{eq:cuts}.
Small changes in the leading digit do not affect the estimates
in \eqref{eq:epsilon} on these blocks.

\subsection{Two conditional estimates at one step}
For a step $\mathscr L$ use $\Omega$ of \eqref{eq:Omega} with
$\rho=N^{-D-6}$ as support margin. Use $A_r=u_r(J)$,
$B_r=u_{r-1}(J)$ and $A'_{r'},B'_{r'}$ on the other side.
For a smooth function $f$ of parity $\sigma$ occurring there set
\[
     R_A=A'_{r'}V_f-g(P)V_f A_r,\qquad
     R_B=B'_{r'}V_f-\sigma g(P)V_f B_r .
\]
Write $\mathfrak n_E^J$ for the local operator seminorm at $J$,
and similarly at $J'$. For each positive cut in $(i,j]$,
\begin{align}
   \mathfrak n_E^J(R_A)+\mathfrak n_E^J(R_B)
   &\le \e^{-c(i-n)/L^2}\sqrt{D_r(E)}+\e^{-N^2},\label{eq:forward}\\
   \mathfrak n_F^{J'}(R_A^*)+\mathfrak n_F^{J'}(R_B^*)
   &\le \e^{-c(i-n)/L^2}\sqrt{D'_{r'}(F)}+\e^{-N^2}.
                                                   \label{eq:reverse}
\end{align}
To justify these estimates apply the two respective reindexings
of Section~\ref{sec:charts}. For the harmonics $|h|\le N^{C_4}$
apply \eqref{eq:relative}--\eqref{eq:epsilon} to one modulation.
The estimate in the tracial representation holds also in the
zero-phase fiber. Indeed one may first multiply on the right by a
continuous spectral cutoff of norm one, equal to one on a smaller
neighborhood of the energy. The norm in any fiber is bounded by
the direct integral norm, by continuity on finite vectors. Shrink the
neighborhood. The total multiplier and partition costs are polynomial
in $N$ by \eqref{eq:gevcoeff}. The free-term restoration error is
bounded by $N^C/q$ times the polynomial value at the input energy,
where $q\ge\e^{c(i-n)}$. For the higher frequencies choose $C_4$
sufficiently large depending on $D$. The tail of \eqref{eq:gevcoeff}
even multiplied by the crude $\exp(CN^{D+1} L)$ bounds after
\eqref{eq:cuts} is at most $\e^{-N^2}$. This proves both estimates.
The second requires the reverse reindexing, since a bound restricted
to input energies has no automatic adjoint version.

Let $\Omega_{\rm sm}$ denote the sum of the smooth contributions.
Disintegrate these submeasures with respect to the \emph{full}
marginal $\nu_\alpha$, and likewise in the reverse direction.
For the contribution of $f$, \eqref{eq:quadratic} and
\eqref{eq:forward} give
\begin{align*}
 &\int\big[(u'_{r'}(F)-g(P)u_r(E))^2+
        (u'_{r'-1}(F)-\sigma g(P)u_{r-1}(E))^2\big]\dd\Omega_f(F\mid E)\\
 &\hspace{20mm}\le C\e^{-c(i-n)/L^2}D_r(E)+C\e^{-2N^2}.
\end{align*}
For detail, insert a continuous factor $h(E)$ on the right of
$R_A,R_B$ in \eqref{eq:quadratic}, that is, use $h(J)$.
On a sufficiently small neighborhood of $E$ use a slightly larger
bound in \eqref{eq:forward}. The limiting normalized trace of
$h(J)^*h(J)$ is $\int |h|^2\dd\nu_\alpha$ by phase equidistribution
and continuity. By continuity of the proposed bound and a finite
partition with sum of squares one we obtain the integral inequality
for every continuous $h$, which implies the conditional inequality.
In the opposite direction use \eqref{eq:reverse} and the second trace
in \eqref{eq:quadratic}, with the bounded factor $\lambda$.

Add over the cuts, adjoining the same constant coordinate 1 on both
sides. The reverse triangle inequality for Euclidean norms removes all
signs even if they depend on the cut. The absolute errors sum to at most
$C\exp(C NL-2N^2)$ and are absorbed since $D_{i,j}\ge1$. This gives
\begin{equation}\label{eq:blockcouple}
 \int\left|\sqrt{D'_{i,j}(F)}-\sqrt{D_{i,j}(E)}\right|^2
                       \dd\Omega_{\rm sm}(F\mid E)
            \le C\e^{-c(i-n)/L^2}D_{i,j}(E).
\end{equation}
Subscripts on the two sides use corresponding indices. The analogous
estimate in the opposite direction uses $D'_{i,j}(F)$.

\subsection{Gluing}
Require that every block at this step have ratio of the square roots
in $[1-N^{-D-5},1+N^{-D-5}]$. By \eqref{eq:blockcouple} and the
bound for the marginal of the remainder, the failure probability
conditional on either endpoint is at most $C N^{-D-6}$. In the reverse
estimate one can use half the tolerance on the reciprocal. Here the
smallest exponent $(i-n)/L^2$ is at least $L^3$ and there are
$O(L^5)$ blocks.

Use the exact marginals to form a Markov chain of the successive
couplings, with equality of energies at $\mathscr S$ steps.
From either end each adjacent pair still has the specified conditional
transition rule in the direction of travel. The probability of any
failure conditional on either end is therefore at most $C N^{-5}$.
On the remaining paths each block sum between the two ends has ratio
in $[1/2,2]$. Now apply \eqref{eq:cuts} only at the two ends and
multiply over the blocks. The ratios of full denominator growth
$q_N/q_k$ and $\tilde q_l/\tilde q_{b_0}$ differ by at most a factor
two by the continuant concatenation formula. This proves
\eqref{eq:compare} by integrating over the successful paths from
each end.

Finally $\log\widetilde W_{b_0}\le C A_* L$ by \eqref{eq:step}.
Use \eqref{eq:ZV}, \eqref{eq:compare} and
$1\le q_N/(q_n\tilde q_l)\le2$ to conclude, under the digit bound
$N^D$ through $N+30$,
\begin{equation}\label{eq:almostpoint}
 \sup_{0\le s\le s_*}
 |X_N(\alpha,s)-X_n(\alpha,s)-X_l(G^n\alpha,s)|
               \le C_{D,s_*}(L^6+A_* L).
\end{equation}
Here \eqref{eq:XZ} is used at all three endpoints.

\section{From mean defect to an almost sure pressure}\label{sec:ergodic}

Take the probability of Theorem~\ref{thm:main}. We have
$|X_j|\le C_{s_*}\log q_j$ by \eqref{eq:X} and $\sum h_i=1$.
Indeed for $s\le1$ the sum of powers of $h_i$ is between $1$
and $q_j^{1-s}$, and for $s\ge1$ the inequalities reverse.
The $L^2$ norm of $\log q_N$ is $O(N)$, since
$\log q_N\le\sum_{i\le N}\log(1+a_i)$ and the one-digit logarithm
has a finite second moment. Fix $D\eta\ge6$. The exceptional probability
that a digit through $N+30$ exceeds $N^D$ is $O(N^{-5})$.
By Cauchy--Schwarz its contribution to \eqref{eq:almost} is
$O_{s_*}(N^{-3/2})$. On the complementary event the defect is also
bounded by $C_{s_*}N L$. Thus in \eqref{eq:almostpoint} one may
replace $A_*$ by $\sum_{n<i\le k}\min(a_i,N)$, since if any term is
truncated this already pays for the crude bound. Its expectation
is $O(L^5 N^{1-\eta}L)$ by stationarity and the tail hypothesis.
This proves \eqref{eq:almost}.

\begin{lemma}\label{lem:stationary}
Let $T$ be an ergodic probability preserving map and $F_n$ real
integrable functions. Suppose
\[
  \E |F_{n+l}-F_n-F_l\circ T^n|\le C(n+l)^{1-\xi},
        \qquad n,l\ge(n+l)/3,\qquad 0<\xi<1.
\]
If $F_n=B_n-C_n+o(n)$ almost surely, $B_n/n$ tends almost surely
to a finite constant and $C_n$ is nondecreasing, then $F_n/n$
converges almost surely to $\lim_n\E F_n/n$, which exists.
If the mean defect is $O(N^{1-\eta}\log^7(2N))$ for $N=n+l$
with $0<\eta\le1$, the mean per step has error
$O(n^{-\eta}\log^7(2n))$.
\end{lemma}
\begin{proof}
Write $f_n=\E F_n$. For each positive integer $h$, doubling from
$h$ and summing the successive errors shows that
$f_{h2^j}/(h2^j)$ has a limit $P_h$ with
$|P_h-f_h/h|\le C'h^{-\xi}$. The stated sharper error follows
by the same sum under the second hypothesis. Splitting $h=u+v$
into nearly equal parts and applying the estimate at $h2^j$
gives $hP_h=uP_u+vP_v$. Induction gives $P_h=P_1$ for all $h$.

Fix $h$, put $m_k=h2^k$,
$D_k=F_{2m_k}-F_{m_k}-F_{m_k}\circ T^{m_k}$.
Repeated doubling gives
\begin{align*}
 &\left|\frac{F_{m_J}}{m_J}
     -2^{K-J}\sum_{i=0}^{2^{J-K}-1}\frac{F_{m_K}}{m_K}\circ T^{i m_K}
                  \right|\\
 &\hspace{12mm}\le
  \sum_{k=K}^{J-1}\frac1{2m_k}\,2^{k+1-J}
                     \sum_{i=0}^{2^{J-1-k}-1}|D_k|\circ T^{2i m_k}.
\end{align*}
By the maximal ergodic inequality for the positive function $|D_k|$
and the map $T^{2m_k}$, the probability that the $k$th term on
the right exceeds $m_k^{-\xi/2}$ for some $J>k$ is at most
$C m_k^{-\xi/2}$. These probabilities are summable. Thus the right
side tends to zero almost surely uniformly in $J>K$ as $K$ grows.
For fixed $K$, Birkhoff's theorem gives convergence of the average
on the left. It does not require ergodicity of $T^{m_K}$.
This gives almost sure convergence on the chosen subsequence.

The limit is invariant under $T$. In fact let
$b_n=\E|F_n-F_{n-1}|$. Splitting at $\lfloor n/2\rfloor$ from the
left in the two terms gives $b_n\le b_{\lceil n/2\rceil}+C'n^{1-\xi}$
for all sufficiently large $n$. Splitting from the right gives
the same recursion for $\E|F_n-F_{n-1}\circ T|$. Both are $o(n)$,
so $\E|F_n-F_n\circ T|/n\to0$. By ergodicity the subsequence limit
is constant. The subsequence is uniformly integrable, since for
fixed $K$ the averages are convex combinations of equidistributed
integrable functions, and the displayed error has expectation bounded
by $C\sum_{k\ge K}m_k^{-\xi}$. Thus the constant is $P_1$ for all
$h$. Intersect the countably many full measure sets, and for fixed
$H$ take $h=H,\ldots,2H$ to obtain grids with successive ratios
at most $1+1/H$. Squeeze $C_n$ between neighboring grid values
and then let $H\to\infty$. This proves convergence along all integers.
\end{proof}

Apply the lemma to $F_n=X_n(\alpha,s)$ with, for instance,
$\xi=\eta/2$. Almost surely the digit bound through $n+30$ holds
for all large $n$ by Borel--Cantelli. By \eqref{eq:XZ}
we may take $B_n=\log q_n$ and $C_n=-\log\av{W_n^{-s}}$, the latter
nondecreasing. The identity
\[
 \prod_{j=0}^{n-1}(G^j\alpha)^{-1}=q_n+q_{n-1}G^n\alpha
\]
and Birkhoff give $\log q_n/n\to\ell$. In particular
$\ell\ge(\log2)/2$ by denominator growth. We obtain \eqref{eq:mean},
with uniformity on compact $s$ intervals by the uniform bound
\eqref{eq:almost}. This also proves continuity of $P$, since
$n^{-1}\E X_n$ is continuous by dominated convergence. Use all
nonnegative rational $s$ and monotonicity to conclude on one set
of full measure
\begin{equation}\label{eq:as}
      \lim_{n\to\infty}\frac{X_n(\alpha,s)}n
       =\lim_{n\to\infty}\frac{\log Z_n(\alpha,s)}n=P(s)
                         \quad(s\ge0).
\end{equation}
Convexity follows by taking the limit of logarithms of power sums.
The endpoint and slope assertions follow from $\sum h_i=1$
and $h_i/q_n\le1/q_n$. Thus $P$ has a unique zero in $(0,1/2]$.

\section{Local geometry and the zero of pressure}\label{sec:geometry}

Fix a simultaneous typical frequency from \eqref{eq:as}. Write
$\kappa=\kappa_{\mathbb P}$. We use additional probability-one
conditions below, all for countable lists of parameters.
Write $I_j(E)$ for the closed interval with center $E\in K$ and
radius $r_j(E)=c_0/(l_{q_j}W_j(E))$ with $c_0$ sufficiently small
for the preceding estimates up to tenfold dilation. Open or
closed endpoints do not affect integrals.

\subsection{Nested intervals in any prescribed open set}
Fix $0<s<\kappa$ and $0<\rho<1/2$. Consider successive terms
$n,m$ of $\lfloor(1+\rho)^j\rfloor$ at large $j$. Almost surely,
eventually all the first $\lceil\log^5(2m)\rceil$ digits after $n$
are at most $\sqrt n$. Indeed the union bound gives a summable
probability on this geometric sequence. Thus $\mathcal E=o(n)$
in Proposition~\ref{prop:localized} with $N=h=m$.
For $I=\tfrac14 I_n(E)$, meaning concentric dilation, it gives
\begin{equation}\label{eq:lower-local}
 q_m\int_I W_m^{-s}\dd\nu
       \ge W_n(E)^{-s}\exp((m-n)P(s)-o(n)),
\end{equation}
uniformly in the center. Choose $C_s$ independent of $\rho$ with
$s C_s>2\ell+2$. The part with
$W_m> W_n(E)\exp(C_s(m-n))$ costs at most
$W_n(E)^{-s}\exp(-(m-n))$ for large $n$, by \eqref{eq:count} and
$\log(q_m/q_n)=(m-n)\ell+o(n)$. On the remaining centers $F\in I\cap K$
we have
\begin{equation}\label{eq:controlled}
 \tfrac14(q_m/q_n)W_n(E)\le W_m(F)\le W_n(E)\exp(C_s(m-n))
\end{equation}
by monotonicity of $S$ and \eqref{eq:CDbounds}.

Choose disjoint intervals $I_m(F)$ at these centers whose fivefold
dilates cover them. A finite choice is possible by the positive
minimum radius at each fixed level. For example, take a remaining
radius at least three quarters of the supremum and discard all
intersecting intervals, then repeat. All chosen intervals are inside
$\tfrac12 I_n(E)$ by the lower bound in \eqref{eq:controlled}.
On the fivefold dilates $W_m$ is comparable to its central value,
and their individual masses are at most $m^C/q_m$. Consequently
\[
          \sum_F W_m(F)^{-s}\ge
                W_n(E)^{-s}\exp((m-n)P(s)-o(n))
                       \ge W_n(E)^{-s}
\]
eventually, uniformly in the parent.

Starting from a sufficiently late level, give the root mass one
and distribute parent masses in proportion to the indicated weights.
The consistent measures on the finite levels give a probability
$\sigma$ on the intersection, which is contained in $K$ by closedness
and uniform shrinking. Each parent has mass at most
$C_{\rm root} W_n(E)^{-s}$. Each point of the intersection is within
half the radius of every parent on its path. Given small $r$, take
successive radii with $r_m(F)/2\le r<r_n(E)/2$.
The ball about the point stays inside the parent, while
\[
          -\log r\le\log W_n(E)+C_s(m-n)+O(\log m).
\]
Since $\log W_n(E)\ge\ell n+o(n)$, the mass distribution principle~\cite{Mattila}
gives dimension at least $s/(1+C_s\rho/\ell)$. Use a sequence
$\rho\downarrow0$ and then $s\uparrow\kappa$. The root can be
chosen inside any given open interval meeting $K$, with no further
exceptional sets.

\subsection{Two stopping levels}
For $s>\kappa$ we show the uniform estimate
\begin{equation}\label{eq:localcover}
 N_r(B(E,R)\cap K)\le(R/r)^s\exp(o(T)),\qquad
                 R=\e^{-t},\quad r=\e^{-T},\quad 0\le t<T,
\end{equation}
where $N_r$ is the maximal cardinality of an $r$-separated set.
On the real line this is equivalent up to constants to covering by
balls of radius $r$. Take $N=\lceil C_0 T\rceil$ with $C_0$ absolute
large. By Fibonacci growth every stopping index below is $\le N/4$.
Apply \eqref{eq:digits} with this $N$.

We need a short gap with controlled digit sum whose start can be
moved. For some $\zeta>0$, almost surely for all large $N$ the
number of digits exceeding $\sqrt N$ among the first $N$ is at most
$N^{1-\zeta}$. Indeed on dyadic $N$ use Markov's inequality at
the smaller threshold $\sqrt{N/2}$ and the expectation bound
$C N^{1-\eta/2}$, then reduce $\zeta$ for interpolation. Thus
within $w_N=\lceil N^{1-\zeta/2}\rceil$ digits after any
$n\le N/4$ one can find $b_0=\lceil L^5\rceil$ consecutive digits
$\le\sqrt N$, by counting disjoint blocks. In \eqref{eq:loc}
starting immediately before those digits, $\mathcal E=o(N)$ uniformly.

Take an $r$-separated set in the ball and group its members $F$
by the two indices
\[
     n=\max\{j:W_j(F)\le1/R\},\qquad
     m=\max\{j:W_j(F)\le1/r\}.
\]
They exist since $W_0=1$. Put $B_F=B(F,N^{-C_1}r)$ with $C_1$
sufficiently large. These balls are disjoint. On each of them all
$W_j$ for $j\le m$ are comparable to the values at $F$, by
\eqref{eq:CDbounds}. Its mass is at least $N^{-C}/q_m$, using
Lemma~\ref{lem:tests} at $m+1$, since $W_{m+1}(F)>1/r$ and the
denominator ratio is at most a power of $N$. Fix any center $F_0$
of the group. All these small balls lie within $B(F_0,3R)$, which
has mass $\le N^C/q_n$ by \eqref{eq:count}.
If $m-n\le2w_N$ the group has size
$\lesN q_m/q_n=\exp(o(N))$ by the digit bound.

Otherwise choose $p$ with $n<p\le n+w_N$ and a good gap immediately
after $p$, as above, starting the search one digit later if necessary.
The loss of two digits leaves the same counting argument valid.
For $y$ in the union $\mathcal U$ of the small balls intersected
with $K$, $W_p(y)\ge c/R$ by comparison with $W_{n+1}(F)$.
Cover $\mathcal U$ by fivefold dilates of disjoint $I_p(y)$
centered there. Each has radius $\le C R$ and mass at least
$N^{-C}/q_p$ before dilation. There are at most $N^C q_p/q_n$
such intervals by \eqref{eq:count} on a fixed dilation about $F_0$.
Apply \eqref{eq:loc} on the fivefold intervals, with start $p$
and end $m$. We obtain
\[
   \#\{\text{group}\}\, r^s
     \lesN q_m\int_{\mathcal U}W_m^{-s}\dd\nu
     \le \e^{o(N)}R^s\,\frac{q_p}{q_n}\frac{Z_m(s)}{Z_p(s)}
     \le \e^{o(N)}R^s .
\]
Indeed $\log(q_p/q_n)=o(N)$, and
$\log Z_m-\log Z_p=(m-p)P(s)+o(N)\le o(N)$ by \eqref{eq:as},
uniformly for all such indices. Summing over at most $N^2$ groups
proves \eqref{eq:localcover}.

For a fixed $\delta>0$ and $r\le R^{1+\delta}$ the logarithm of
$R/r$ is at least $\delta T/(1+\delta)$. Thus the error can be
absorbed by any fixed further power of $R/r$. This gives the
quasi-Assouad and upper box bounds and the upper bound for each
Assouad spectrum parameter. For the reverse bound at a fixed
$\vartheta\in(0,1)$, iterate any such cover from a sufficiently small
fixed radius $R_0$ at radii $R_j=R_0^{\vartheta^{-j}}$. The number
of balls required is at most $C_0 C^j(R_0/R_j)^s$ if $s$ is an
admissible exponent, since centers may be chosen in the set using
a maximal separated set. As $j=o(\log(1/R_j))$, the Hausdorff
dimension is at most $s$. The same reasoning applies in every
open interval meeting $K$. The usual inequalities between Hausdorff,
packing and box dimensions now prove Theorem~\ref{thm:main}.

\section{Strict inequality in the Lebesgue class}\label{sec:strict}

The Gauss density is invariant, by summing the inverse-branch
Jacobians against it. For ergodicity, take a Lebesgue density point
of an invariant set of positive measure. In the continued fraction
cylinders shrinking to that point the relative measure of the
complement tends to zero. The inverse branch onto each cylinder
has derivative of modulus $(q_n+q_{n-1}x)^{-2}$, of distortion
at most four. Invariance gives zero measure of the complement on
$(0,1)$. Integrating $-\log x$ against the density by the alternating
series gives $\ell=\pi^2/(12\log 2)$. Also
\begin{equation}\label{eq:digitlaw}
    \mathfrak g(a_1=j)=\frac1{\log 2}
          \log\left(\frac{(j+1)^2}{j(j+2)}\right).
\end{equation}
We give a proof of strictness using only the upper bound for $P(s)$
near zero. The key is to let the length in \eqref{eq:mean} grow
with $1/s$.

\subsection{A polynomial at a growing digit}
Suppose the digits through $N+30$ are bounded by $N^6$. Use a
denominator $q=q_j$, $j<N$, $Q=q_{j+1}$, $a=a_{j+1}$ with
\begin{equation}\label{eq:large}
                           N^{3/4}\le a\le N^{4/5}.
\end{equation}
We work uniformly over this range, including small $q$.
Let $g^0(y)=\prod_{h=1}^q 2\sin(y+\pi hp/q)=2\zeta\sin(qy)$
with $\zeta=\pm1$ by factoring over roots of unity. On the sine fiber put
\[
    D(y)e_j=g^0(y+j\theta)e_{j+q}+g^0(y+(j-q)\theta)e_{j-q}.
\]
It has norm at most four. We claim
\begin{equation}\label{eq:omega}
  \omega=\sup_y\|P_q(J(y))-D(y)\|
           \le C\frac{L}{a}\left(1+\frac{\log(2q)}a\right)=o(1).
\end{equation}
To check the product estimate, use the residue comparison proving
\eqref{eq:prodBd}. This time divide the factors of $G_q(y)$ by
the actual rational factors with angles $\pi(r+v)/q$.
For $r\ne0$ the ratios are positive and their logarithms are
\[
    (h_r/q)\Delta\cot(\pi r/q)+O(1/(a r^2)).
\]
Indeed $|v|\le1/2$, and replacing the perturbed cotangent by the
one at $\pi r/q$ costs $O(1/(a r^2))$. The sum is $O(L/a)$ by
\eqref{eq:cancel}. At $r=0$ first multiply the ratio by $g^0(y)$,
using $|\sin(\pi v)/\sin(\pi v/q)|\le q$ and continuity at zero.
The change here is $O(q|\Delta|)$. Thus
$\|G_q-g^0\|_\infty\le C L/a$. Similarly, the ratio expansion in
$C_{q-1,k}$ on a prefix now costs $O(L/a)$ in the logarithm,
since its single shift is $-\Delta$. Hence
\[
   R_q^*=\sum_{k=1}^{q-1}|C_{q,k}|
       \le C|s_q|\sum_{k=1}^{q-1}|s_k|^{-1}\le C\log(2q)/a .
\]
The empty sums for $q=1$ cause no change.

In \eqref{eq:prod}, the extreme terms at the rational angle give
$g^0$, and their change in supremum norm is $O(q|\Delta|)$.
Reading the middle terms as a convolution symbol gives
\[
         \sup_v\left|\sum_{k=1}^{q-1} C_{q,k}\e^{\ii kv}\right|
                              \le C L/a .
\]
Now in \eqref{eq:poly} replace every $G_q$ by $g^0$, at a cost
$\le (2+R_q^*)C L/a$ by the triangle inequality over the shifted
diagonals. The extreme shifts then give $D(y)$. Expanding $g^0$
into its two exponentials, each middle part is a convolution after
a diagonal unitary, with the preceding symbol up to modulation and
a change of variable. This proves \eqref{eq:omega}. The right side
tends to zero since $\log(2q)\le C N L$.

\subsection{Growth and a test with arbitrary lower degree weight}
For $E\in K$ put $w=|P_q(E)|\le5$. We claim
\begin{equation}\label{eq:block-growth}
   \log(S_Q(E)/S_q(E))\ge c_1 a w^2-C a\omega^2-C .
\end{equation}
For $w\ge32\omega$, $w>0$, let $U_m$ consist of the $q$ components
of the endpoint solution starting at $mq$. The equation
$P_q(J)u=P_q(E)u$ is block tridiagonal and $U_{-1}=0$.
Diagonal blocks have norm $\le\omega$. The coupling between blocks
$m$ and $m+1$ for $m\ge0$ has norm at most
\[
    2\max_{mq\le j<(m+1)q}|\sin(j\Delta)|+\omega
                 \le 2\pi(m+1)/a+\omega .
\]
For $0\le m<b_*=\lfloor aw/100\rfloor$ the three norms are at most
$w/8$, omitting the left input at $m=0$. Hence
$7\|U_m\|\le\|U_{m-1}\|+\|U_{m+1}\|$, and
$\|U_{b_*}\|\ge 6^{b_*}\|U_0\|$ by induction.
Now $(b_*+1)q\le Q$ and $w^2\le5w$ suffice. At smaller $w$ use
monotonicity. This proves \eqref{eq:block-growth}.

For every real polynomial $f$ of degree $<q$,
\begin{equation}\label{eq:testP}
    \int P_q(E)^2 f(E)^2\dd\nu(E)=(4+O(\omega))\int f^2\dd\nu .
\end{equation}
Indeed $D^2$ has shifts $0,\pm2q$ and its diagonal has constant
term four and other phase frequencies $\pm 2q$. The spatial and
phase degrees of $f(H)^2$ are both less than $2q$, so only the
constant contributes to the trace. The norm estimate
\eqref{eq:omega} costs $C\omega$ times the trace of $f(H)^2$.

\begin{proof}[Proof of Theorem~\ref{thm:gauss}]
Let $N=\lceil s^{-10/9}\rceil$. At each step satisfying
\eqref{eq:large} set $t=c_1 s a=o(1)$, and choose the polynomial
\[
        g_q(E)=1-\tfrac12 t P_q(E)^2+C_2 t^2
                          \ \ge\ \e^{-t P_q(E)^2/2}\quad(E\in K)
\]
with an absolute $C_2$ large enough. By \eqref{eq:testP},
\[
       \int g_q^2 f^2\dd\nu\le\e^{-2t}\int f^2\dd\nu
                                  \qquad(\deg f<q)
\]
for small enough $s$. In increasing order these selected denominators
grow by at least $N^{3/4}$ between successive selections. Thus the
product of all earlier $g$'s has degree less than the current $q$.
Use \eqref{eq:block-growth} at the selected steps and monotonicity
elsewhere. Integrating the product of squares from the last factor
backwards, absorbing $C s a\omega^2+C s$ per selected step, yields
\[
      \log Z_N(s)\le (1-s)\log q_N
        -c s\sum_{i=1}^N a_i\one_{\{N^{3/4}\le a_i\le N^{4/5}\}} .
\]
Use \eqref{eq:XZ} to pass to $X_N$ with $O(L)$ cost on the digit
event. On its complement use $X_N\le\log q_N$. Removing the
indicator of the digit event from the truncated sum in expectation
costs at most $N^{1+4/5}O(N^{-5})$. By \eqref{eq:digitlaw} its
unrestricted expectation is at least $c N\log N$.
Use $\E\log q_N=N\ell+O(1)$ and \eqref{eq:mean}. We get
\[
              P(s)\le\ell-c s\log N+O(\log^7(2N)/N).
\]
The error is $o(s)$ by our choice of $N$. This proves the pressure
bound in \eqref{eq:strict}. For small $s>0$ the pressure lies strictly
below the chord $(1-2s)\ell$ joining its values at zero and one.
Convexity then gives $P(1/2)<0$, proving the dimension assertion.
\end{proof}

\section{A convergent expression using only finite chains}\label{sec:value}
We make the value in Theorem~\ref{thm:gauss} explicit as a
convergent series, without access to a typical infinite sequence.
The discretization below is chosen for simplicity. Its cost is large.

For $n\ge2$ let $\mathcal W_n$ be all words of length $n$ over
$1,\ldots,n^5$. For $w\in\mathcal W_n$ let
\[
 \alpha_w(x)=\frac{p_n+x p_{n-1}}{q_n+x q_{n-1}},\qquad
      0\le x\le 1,\qquad q=q_n,\qquad
      M_w=n^2(100q)^{5q}.
\]
Take the $M_w$ equal subintervals $I$ of $[0,1]$ with midpoints $x_I$.
For $I=[a,b]$ set
\[
       c_{w,I}=\frac{|\log(1+\alpha_w(b))-\log(1+\alpha_w(a))|}
                        {\log 2}.
\]
At $\alpha_w(x_I)$ form the chain of length $q$, regardless of
any alternative continued fraction convention at a rational.
Define $r_n$ as the zero in $[0,1/2]$ of the finite expression
\[
   \frac1n\sum_{w\in\mathcal W_n}\sum_I c_{w,I}
           \log\sum_{i=1}^q\left(\frac{h_i(\alpha_w(x_I))}{q}\right)^s .
\]
Each zero exists and is unique by the same slope and convexity bounds
as for \eqref{eq:X}. Then
\begin{equation}\label{eq:series}
 \boxed{\displaystyle
 \kappa_{\mathfrak g}=
         r_2+\sum_{j=1}^{\infty}(r_{2^{j+1}}-r_{2^j}),\qquad
  |r_n-\kappa_{\mathfrak g}|\le C\,\frac{\log^7(2n)}n .}
\end{equation}
The series converges absolutely. The large mesh counts are unnecessary
for practical exploratory sampling, which has different error issues.

To prove the formula, deleting words with a digit above $n^5$ costs
$O(n^{-2})$ in the normalized expectation uniformly in $s\in[0,1/2]$
by Cauchy--Schwarz. The coefficients $c_{w,I}$ are exactly the
Gauss masses of the subcylinders. On each closed word interval the
bonds with $1\le j<q$ satisfy $|s_j|\ge 2/q$ by best approximation
and passage to the endpoints. The eigenvalues are simple and in
$[-4,4]$. As functions of $x$ their derivatives are bounded by
$4\pi q$, by the norm of the matrix derivative and
$|\alpha_w'(x)|\le 1$. At an eigenvalue $E=x_i$, one has
$h_i=1/S_q(E)$ by \eqref{eq:rec}. For completeness, for $j<q$
the recurrence and differentiation along the eigenvalue give
\[
 |u_j|\le(4q)^j,\qquad
       |u_j|+|\partial_x u_j|\le (100q)^{2j}.
\]
Indeed $|\alpha_w'|\le q^{-2}$ gives $|s_j'|\le2\pi/q$ and
$|x_i'|\le 4\pi/q$. The recurrence multiplies the maximum of the
preceding absolute values by at most $3q$. Differentiating it after
multiplication by $s_{j+1}$ and using the bound just obtained on
$|u_{j+1}|$ shows that the maximum of the preceding pair norms
$|u|+|\partial_x u|$ grows by a factor of at most $100q$.
It follows that $|\partial_x\log h_i|\le (100q)^{4q}$ since
$S_q\ge1$. The derivative of the logarithmic sum has at most this
bound, being $s$ times a weighted average. Thus the quadrature error
before division by $n$ is at most $n^{-2}$. Combine with
\eqref{eq:mean} and the slope bound for $P$. Summing the errors
at dyadic $n$ proves absolute convergence in \eqref{eq:series}.

Each finite expression uses positive endpoint weights of explicitly
given matrices with algebraic entries at rational frequencies.
Formula \eqref{eq:series} identifies an exact limit. It supplies
neither a closed form in familiar constants nor, with the unevaluated
constant $C$, a usable numerical interval at a prescribed tolerance.

\section*{Verification scope}
\addcontentsline{toc}{section}{Verification scope and references}
The proposed proof depends particularly on the increment estimate
\eqref{eq:variation}, the order of limits in removing the small
denominator in Section~\ref{sec:axis}, the two conditional uses
of the column estimate in Section~\ref{sec:local}, and the two
distinct reindexings in Section~\ref{sec:charts}. The real-line
coupling uses the full marginals even when a submeasure is being
estimated. The error bound in Section~\ref{sec:value} uses the
original frequency within each cylinder. It does not assert the
same rate at the convergent alone.

The sine-binomial recursion and the algebraic scattering relations
have separate Lean checks. No formal proof of the analytic estimates
or of the main theorems is claimed. Numerical tests are not used as
assumptions. The claims in the paper, including the scope of the
proposed improvements, need expert verification.

\par\medskip\noindent\textbf{Author contribution and AI use.} Yunkang Wang set the research direction and chose among alternative
approaches at key stages. Generative AI developed the proposed mathematical
arguments and drafted the manuscript. OpenAI Codex prepared this revision.
The main proofs await independent verification.


\begin{thebibliography}{99}
\bibitem{BJK}
S.~Becker, S.~Jitomirskaya, and I.~Krasovsky,
\emph{Critical almost Mathieu operator: hidden singularity, gap continuity,
and the Hausdorff dimension of the spectrum}, \arxiv{1909.04429v2} (2026).
\bibitem{Kopp}
G.~S.~Kopp, \emph{The Shintani--Faddeev modular cocycle: Stark units
from $q$-Pochhammer ratios}, \arxiv{2411.06763v3} (2025).
\bibitem{LY}
J.~Li and J.~You,
\emph{The diffusion exponent of the critical almost Mathieu operator},
\arxiv{2612.27780v1} (2026).
\bibitem{Mattila}
P.~Mattila, \emph{Geometry of Sets and Measures in Euclidean Spaces: Fractals and Rectifiability},
Cambridge Studies in Advanced Mathematics 44, Cambridge University Press (1995).
\bibitem{QW}
Y.~Qu and P.~Wang, \emph{Almost sure lower bound for the Hausdorff
dimension of the spectrum of critical AMO}, \arxiv{2611.33930v1} (2026).
\bibitem{Zhan}
X.~Zhan,
\emph{A Proof of Bellissard's Dimension Conjecture},
\href{https://hexagonmath.org/2612.05867v1}{\texttt{hexagon:2612.05867v1}}
(22 December 2026).
\bibitem{LLQW}
W.~Y.~Liu, Y.~Lv, Y.~Qu and P.~Wang,
\emph{Bellissard's Conjecture and the Dry Ten Martini Problem for the
Critical Almost Mathieu Operator},
\href{https://hexagonmath.org/2612.06447v1}{\texttt{hexagon:2612.06447v1}}
(23 December 2026).
\end{thebibliography}
\end{document}